\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\providecommand{\VerificationURL}{https://github.com/gurvir15/hemisphere-rigidity/tree/cd885119323a19d60b0891c0b32c22939c50d2be}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\circip}[2]{\left\langle #1,#2\right\rangle_{\mathbb T}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\fp}{\operatorname{f.p.}}
\newcommand{\atanh}{\operatorname{arctanh}}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\crit}{v_{\rm crit}}
\newcommand{\Pol}{\mathcal P}
\newcommand{\lineH}{\mathcal L}
\hypersetup{pdftitle={Hemisphere rigidity for odd spherical transforms and the Grothendieck constant of order three},pdfauthor={Gurvir Singh}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Sph}{\mathbb S^2}

\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\artanh}{\operatorname{arctanh}}
\newcommand{\PV}{\operatorname{p.v.}}
\newcommand{\KG}{K_{\mathrm G}(3)}
\newcommand{\Hb}{H_{\mathrm{bin}}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\newcommand{\dd}{\,\mathrm d}
\title[Hemisphere rigidity and the Grothendieck constant]{Hemisphere rigidity for odd spherical transforms and the Grothendieck constant of order three}
\author{Gurvir Singh}
\thanks{Harish-Chandra Research Institute, Prayagraj, India. Email: \href{mailto:gurvir15@gmail.com}{\texttt{gurvir15@gmail.com}}.}
\date{December 4, 2026, revised December 14, 2026 (version 3)}
\begin{document}
\begin{abstract}
Let $W$ be the principal-value operator with kernel $1/(x\cdot y)$ on the two-sphere with probability area measure. We prove that $\int |Wf-s|\dd\sigma\leq\log(2\cosh s)$ for every real $|f|\leq1$ and every real $s$. Equality at one finite shift characterizes hemisphere signs. At zero shift this answers a question of Marseille Team Maths. By duality the shifted inequality gives a sharp binary entropy inequality for sets. For the bilinear inequality at zero shift, a deficit $\delta$ forces both responses to be within $O(\delta^{1/4})$ in $L^1$ of a common hemisphere. The exponent is sharp. We prove unique hemisphere optimality for all kernels $\sgn(t)|t|^k$, $-1\leq k\leq1$, settling two conjectures in Liu's thesis. Averaging over orthonormal frames also gives a coupling whose conditional expectation preserves polynomial degree.
Let $P_1$ project onto the first spherical harmonics. For $A_\eps=(1+\eps)W-\eps P_1$, aligned hemisphere pairs lose optimality for every $\eps>0$. As $\eps\downarrow0$, the excess of the sign norm over the hemisphere score is $\frac98\eps^2-\frac{45}{16}\eps^3+O(\eps^4)$. A threefold displacement with a ninth-frequency correction attains both coefficients. We obtain $0.692377412<\min_{\eps\in\R}\|A_\eps\|_{\infty\to1}<0.692388556$. The upper estimate gives $v_{\rm crit}<0.692388556$ for projective measurements on the two-qubit Werner state. Every minimizing parameter lies between $0.013$ and $0.05$, where the vector optimum is one.
\end{abstract}
\maketitle
\noindent\textbf{AI disclosure.} The mathematical ideas, derivations and proofs presented in this paper, including the central harmonic-logarithm argument and its consequences, were developed by generative AI (OpenAI's ChatGPT) in an interactive research investigation directed by the author. Generative AI also wrote the manuscript and verification code and assisted in checking and refining the arguments.

\section{Introduction and main results}

Let $\sigma$ be the rotation-invariant probability measure on $\Sph$.
For a unit vector $p$ write $h_p(x)=\sgn(p\cdot x)$, with arbitrary values on the equator.
Consider the singular integral
\begin{equation}\label{eq:Wdef}
 Wf(x)=\PV\int_{\Sph}\frac{f(y)}{x\cdot y}\dd\sigma(y).
\end{equation}
A hemisphere gives $Wh_p(x)=\artanh(p\cdot x)$ and hence $\norm{Wh_p}_1=\log 2$, as evaluated in \cite[Section~5.3]{Liu}.
Can any measurable $f$ taking values in $[-1,1]$ give a larger norm?
The answer determines the classical score of a proposed extremal operator for the real Grothendieck constant of order three.

Liu \cite[Conjecture 5.3.3]{Liu} conjectured that hemispheres maximize this norm.
Marseille Team Maths ask the same question in \cite[Section~14]{Marseille}, where the operator is denoted by $T$.
As summarized there, their analytic supplement \cite{Supplement} proves the bound for functions of height alone or longitude alone about a fixed axis, and for $|f|\leq1$ in the span of at most five hemisphere signs with arbitrary poles.
We prove the bound for every measurable response and determine all equality cases, even after an arbitrary shift.

Throughout, the principal value in \eqref{eq:Wdef} is the strong $L^2$ limit obtained by restricting to $|x\cdot y|>\eta$ and letting $\eta\downarrow0$ (Lemma~\ref{lem:spectral}).
All responses are real, all pointwise constraints hold almost everywhere, and all logarithms are natural.

\begin{theorem}[Sharp shifted inequality and rigidity]\label{thm:main}
For every real measurable $f$ on $\Sph$ with $|f|\leq1$ almost everywhere and every $s\in\R$,
\begin{equation}\label{eq:main}
 \int_{\Sph}|Wf(x)-s|\dd\sigma(x)\leq \log(2\cosh s).
\end{equation}
For any fixed finite $s$, equality holds if and only if $f=h_p$ almost everywhere for some $p\in\Sph$. In particular,
\begin{equation}\label{eq:sharpnorm}
 \norm{W}_{\infty\to1}=\log2,
\end{equation}
and hemispheres are the only norm maximizers, modulo rotations and null sets.
\end{theorem}

Our proof uses two ways of sampling an orthonormal frame $(x,y,n)$.
With $n$ fixed we express $Wf(x)$ as a circular Hilbert transform of a semicircle average evaluated at $y$.
The average and its Hilbert transform are the real and imaginary boundary values of a holomorphic function.
With $x$ fixed, $Wf(x)$ stays constant while the semicircle slides around $x^\perp\cap\Sph$.
For odd inputs the absolute value of this average is bounded by a triangular wave whose values are uniformly distributed on $[0,1]$.
Applying this comparison inside a harmonic logarithm yields \eqref{eq:main}.
Equality forces the restriction of the input to almost every great circle to be a semicircle sign.

Since the right side of \eqref{eq:main} is the shifted absolute moment of $Wh_p$, the theorem compares the full output distributions.
We write $\cx$ for convex order, defined in Section~\ref{sec:entropy}.
\begin{theorem}[Convex order and entropy]\label{thm:convexintro}
Let $X$ have distribution $\sigma$, and let $U$ be uniform on $[-1,1]$. Then, for every real $|f|\leq1$,
\begin{equation}\label{eq:cxintro}
 Wf(X)\cx \artanh U.
\end{equation}
For any measurable $E\subset\Sph$ with $m=\sigma(E)$,
\begin{equation}\label{eq:entintro}
 \norm{W\one_E}_1\leq\frac12\Hb(m),\qquad
 \Hb(m)=-m\log m-(1-m)\log(1-m),
\end{equation}
where $0\log0=0$. If $0<m<1$, equality in \eqref{eq:entintro} holds precisely for spherical caps of area $m$, up to null sets.
\end{theorem}

\subsection{The odd power family}
The operator $W=W_{-1}$ is the singular endpoint of the family
\begin{equation}\label{eq:Wkdef}
 W_k f(x)=\int_{\Sph}\sgn(x\cdot y)|x\cdot y|^k f(y)\dd\sigma(y),
 \qquad -1<k\leq1.
\end{equation}
Liu's thesis, based on joint work with Bhattiprolu and Hein\"avaara, proves uniqueness for $k=0,1$ and conjectures it for the entire interval $(-1,1]$ \cite[Theorem~4.3.4, Proposition~5.3.4 and Conjecture~5.3.2]{Liu}.
At $k=-1$, Conjecture~5.3.3 asserts only optimality.
We first prove uniqueness at this endpoint and then transfer the distributional comparison to the other exponents by averaging spherical Poisson operators.

\begin{theorem}[The entire interpolation family]\label{thm:kintro}
For each $k\in[-1,1]$, the unique maximizers of $\norm{W_k f}_1$ over real $\norm{f}_\infty\leq1$ are $h_p$, $p\in\Sph$. Moreover,
\begin{equation}\label{eq:knormintro}
 \norm{W_k}_{\infty\to1}=
 \begin{cases}
 \log2,&k=-1,\\[2mm]
 \displaystyle\frac{1-c_k}{k+1},&-1<k\leq1,
 \end{cases}
 \qquad c_k=\frac{\Gamma((k+2)/2)}{\sqrt\pi\,\Gamma((k+3)/2)}.
\end{equation}
For $X\sim\sigma$ and every real $|f|\leq1$, we have $W_kf(X)\cx W_kh_p(X)$ for the entire interval.
\end{theorem}

\begin{remark}[Normalization]\label{rem:norm}
If $T_t$ is the probability average on the latitude $x\cdot y=t$, disintegration of $\sigma$ gives $W_k=\tfrac12\int_{-1}^1\sgn(t)|t|^k T_t\dd t$, with a principal value at $k=-1$.
Since $T_t(p\cdot x)=t(p\cdot x)$, the degree-one multiplier of $W$ is one, as in \cite[Eq.~(3.7) and Proposition~3.4.3]{Liu}.
The latitude formulas written with $\dd t$ in \cite[Sections~1.2 and~5.3]{Liu} give twice our operator.
This factor matters for the norm and cancels in the ratio of vector and sign optima.
\end{remark}

\subsection{What the shifts determine}
Write $m_f=\int xf(x)\dd\sigma(x)$, and let $\Pol_N$ denote the restrictions of real polynomials of total degree at most $N$ to the indicated domain. The comparison in \eqref{eq:cxintro} concerns only the marginal distributions. Keeping the shifts in its proof identifies a particular joint distribution.
\begin{theorem}[A degree-preserving coupling]\label{coupling}
For every $|f|\leq1$ there is a joint law of $X\sim\sigma$ and $T\sim{\rm Unif}[-1,1]$ such that, with $H=\atanh T$,
\begin{align}
 \E[H\mid X]&=Wf(X), & \E[X\mid T=t]&=2m_ft,\label{regress}\\
 K_fg(t)&:=\E[g(X)\mid T=t]\in\Pol_N([-1,1])
 &&\text{if }g\in\Pol_N(\Sph).\label{poly}
\end{align}
The law of $H-Wf(X)$ given $X$ is symmetric. The same coupling works for every $N$.
\end{theorem}
One consequence is an exact reduction of the sign problem with one polynomial response to a one-dimensional extremum. The coupling also lets us estimate the cost of a shift that varies with the measurement direction. We use this freedom to control the relative angle of two response moments.

\subsection{The Grothendieck problem}
For a real matrix $M=(M_{ij})\in\R^{m\times n}$, define
\begin{align*}
 C(M)&=\max_{a_i,b_j\in\{-1,1\}}\sum_{i,j}M_{ij}a_i b_j,\\
 Q_3(M)&=\max_{u_i,v_j\in\Sph}\sum_{i,j}M_{ij}\,u_i\cdot v_j.
\end{align*}
The real Grothendieck constant of order three is
\begin{equation}\label{eq:kgdef}
 \KG=\sup_{m,n\geq1,\, M\ne0}\frac{Q_3(M)}{C(M)}.
\end{equation}
Its reciprocal $\crit=1/\KG$ is the projective locality threshold of two-qubit Werner states \cite{AcinGisinToner}.
Finite Bell inequalities and local models give complementary bounds \cite{Designolle}.
Bhattiprolu and Hein\"avaara proposed the value $1/\log 2$ \cite[Section~3.15]{Heinavaara}.
The associated conjecture of Hein\"avaara is that $W$ realizes the extremal ratio \cite[Conjectures~1.2.1 and~1.2.2]{Liu}.

The key is the degree-one correlation of the maximizing pairs. Let $P_1$ denote orthogonal projection onto the first spherical harmonics. We show that
\[
 \inner{f}{Wg}=\log 2
 \quad\Longrightarrow\quad f=g=h_p\ \text{for some }p\quad\text{and}\quad
 \inner{f}{P_1g}=\frac34
\]
for $|f|,|g|\leq1$.
Since $3/4>\log2$, this rules out the probability law on maximizing pairs described in \cite[Section~14]{Marseille}.
It also identifies a direction in which the sign optimum decreases while the vector optimum stays fixed.

To see how far this argument goes, let $P_j$ denote orthogonal projection onto spherical harmonics of degree $j$ and put
\begin{equation}\label{A}
 L=\log2,\quad A_\eps=(1+\eps)W-\eps P_1,\quad
 N(A)=\|A\|_{\infty\to1},\quad
 \lineH(\eps)=(1+\eps)L-\tfrac34\eps .
\end{equation}
Here $\lineH(\eps)$ is the score of any aligned pair of hemispheres.
\begin{theorem}[Sharp departure from hemispheres]\label{main}
For $0\leq\eps\leq1/2$, $A_\eps$ fixes the coordinates and has $L^2$ operator norm one. One has $N(A_\eps)=\lineH(\eps)$ for $-1\leq\eps\leq0$ and $N(A_\eps)>\lineH(\eps)$ for every $\eps>0$. As $\eps\downarrow0$,
\begin{equation}\label{sharp}
 N(A_\eps)=L+(L-\tfrac34)\eps+\tfrac98\eps^2-\tfrac{45}{16}\eps^3+O(\eps^4).
\end{equation}
Both coefficients of the excess are attained asymptotically by opposite displacements of the equator. In the slope coordinate $u=x_3/\sqrt{1-x_3^2}$ their boundaries are
\[
 u=\pm\left(a\cos(3\phi)-\tfrac14a^3\cos(9\phi)\right),\qquad
 a^2=\frac{3\eps}{1+\eps}.
\]
\end{theorem}
The argument also gives a stability theorem. If $\ip{Wf}{g}=L-\delta$ for responses bounded by one, then
\begin{equation}\label{stabilityintro}
 \inf_{p\in\Sph}\big(\norm{f-h_p}_1+\norm{g-h_p}_1\big)=O(\delta^{1/4})
 \qquad(\delta\downarrow0).
\end{equation}
No larger exponent is possible. The same threefold deformations that attain the quadratic coefficient in \eqref{sharp} show sharpness in \eqref{stabilityintro}.

At fourth order in the amplitude, a Fourier identity singles out the third mode among smooth profiles, up to an infinitesimal rotation. At sixth order we can improve the pairing by adding the ninth mode. For the reverse bound we use the conditional moments in Theorem~\ref{coupling} to estimate the cost of shifting the zero of a response. This estimate is uniform over measurable responses and requires no regularity of maximizing boundaries.
\begin{theorem}[Range of the affine perturbation]\label{range}
With the normalization in \eqref{A},
\begin{equation}\label{interval}
 0.692377412<\min_{\eps\in\R}N(A_\eps)<0.692388556 .
\end{equation}
Every minimizing parameter lies in $(0.013,0.05)$, where the continuous three-dimensional vector optimum equals one. In particular,
\begin{equation}\label{num}
 \crit<0.692388556,\qquad \KG>1.44427574 .
\end{equation}
\end{theorem}
The upper bound in \eqref{interval} follows from estimates for arbitrary signs and elementary polynomial comparisons. For the left side we use a pair of signs with two angular frequencies and a finite rational calculation. A second pair helps locate the minimum. The lower bound on these norms gives no lower bound on $\crit$.

\subsection{Comparison with other bounds}
Marseille Team Maths \cite[Theorem 1.1]{Marseille} obtain $1.44063581809<\KG\leq1.4452157418528$. Their Theorem 1.3 describes a transition in hemisphere optimality for the cubic kernels $t-ct^3$. The perturbation in \eqref{A} starts at a singular kernel. We determine its expansion through third order and exhibit the two angular frequencies that realize it.

In the sixteen-rotation revision of \cite{Pokutta}, Pokutta reports the computer-assisted bounds
\begin{equation}\label{external}
 1.44434386422<\KG<1.445215237167 .
\end{equation}
His degree-21 kernel gives a sign score below $0.692355902752$ with vector score one. This is stronger than \eqref{num}. In view of \eqref{interval}, no sharpening of the estimate for $N(A_\eps)$ alone can recover that score with the coordinate assignment. Equation~\eqref{sharp} identifies how the sign optimum departs from its tangent at zero, and \eqref{interval} bounds the total improvement available along this line of operators.

Sections~\ref{sec:spectral}--\ref{sec:interpolation} prove the rigidity and comparison theorems. Section~\ref{sec:kg} derives $\KG>1/\log2$ directly. We then address the two perturbation questions raised in the preceding version. Section~\ref{sec:kernel} constructs the coupling and Section~\ref{sec:def} proves stability. Section~\ref{sec:shape} gives the matching examples for \eqref{sharp}. Section~\ref{sec:tilt} proves the uniform upper estimate and treats a fixed positive perturbation. Section~\ref{sec:floor} bounds the minimum from below.

\section{Spectral realization and hemisphere profiles}\label{sec:spectral}
We collect the spectral facts needed below.
Let $\mathcal H_l$ be the space of spherical harmonics of degree $l$, $P_l$ its orthogonal projector, and $L_l$ the Legendre polynomial normalized by $L_l(1)=1$.
The addition formula for the probability measure $\sigma$ gives the projection kernel $(2l+1)L_l(x\cdot y)$.
In particular $P_1$ has kernel $3x\cdot y$.
The Funk--Hecke formula then gives the multiplier of a zonal kernel $w(x\cdot y)$ as $\tfrac12\int_{-1}^1w(t)L_l(t)\dd t$.
The odd cosine transforms and their inversion properties are part of a classical theory described in \cite{Rubin}.
We record the elementary computations in the present normalization.

\begin{lemma}[Multipliers and endpoint]\label{lem:spectral}
For $-1<k\leq1$ the even-degree multipliers of $W_k$ vanish, and the odd-degree multipliers are
\begin{equation}\label{eq:lambda}
 \lambda_{2n+1}(k)=\int_0^1 t^k L_{2n+1}(t)\dd t
 =\frac{(-1)^n}{k+2}\frac{((1-k)/2)_n}{((k+4)/2)_n},\qquad n\geq0,
\end{equation}
where $(a)_n=a(a+1)\cdots(a+n-1)$ and $(a)_0=1$. At $k=-1$ these become
\begin{equation}\label{eq:lambdaW}
 \lambda_{2n+1}=(-1)^n\frac{(2n)!!}{(2n+1)!!}
 =(-1)^n\frac{(1)_n}{(3/2)_n}.
\end{equation}
The operator $W=\sum_{n\geq0}\lambda_{2n+1}P_{2n+1}$ is compact and self-adjoint on $L^2$, has $\norm{W}_{2\to2}=1$, and is the strong $L^2$ limit of the truncated kernels $\one_{\{|t|>\eta\}}/t$.
Also
\begin{equation}\label{eq:opconv}
 \lim_{k\downarrow-1}\norm{W_k-W}_{2\to2}=0.
\end{equation}
\end{lemma}
\begin{proof}
The even multipliers vanish by parity. For $k>l-1$, Rodrigues' formula, $l$ integrations by parts, and the beta integral yield
\[
 \int_0^1 t^kL_l(t)\dd t
 =\frac{\sqrt\pi\,\Gamma(k+1)}{2^{k+1}\Gamma((k-l+2)/2)\Gamma((k+l+3)/2)}.
\]
For odd $l$ the integral is analytic in $\operatorname{Re}k>-2$ because $L_l(t)=O(t)$ at zero.
The ratio of the expressions at $l+2$ and $l$ is $(k-l)/(k+l+3)$, interpreted by continuation at any zeros.
Starting with the integral at $l=1$, which is $1/(k+2)$, gives \eqref{eq:lambda} and its continuous endpoint value \eqref{eq:lambdaW}.
The formula
\begin{equation}\label{eq:moment}
 |\lambda_{2n+1}|=\int_0^1(1-u^2)^n\dd u
\end{equation}
follows by a beta integral.
Thus the absolute multipliers decrease to zero, with largest value one and largest value beyond degree one equal to $2/3$.
This proves compactness and the $2\to2$ norm claim.
For $-1<k\leq1$, \eqref{eq:lambda} gives $|\lambda_{2n+1}(k)|\leq |\lambda_{2n+1}|$.
Termwise convergence together with this uniform tail bound proves \eqref{eq:opconv}.

For the cutoff claim, its multiplier in odd degree $l$ is $\int_\eta^1 L_l(t)/t\dd t$.
These integrals are uniformly bounded in $l$ and $\eta$.
For $l=1$ this is immediate.
For odd $l\geq3$, the trigonometric polynomial $L_l(\cos\theta)$ has degree $l$ and supremum norm one.
Bernstein's inequality gives $|L_l'(t)|\leq l/\sqrt{1-t^2}$.
Since $L_l(0)=0$, the integral of $|L_l(t)|/t$ over $[0,1/l]$ is uniformly bounded.
On $[1/l,1]$, Cauchy--Schwarz and Legendre orthogonality give
\[
 \int_{1/l}^1\frac{|L_l(t)|}{t}\dd t
 \leq\left(\frac{l-1}{2l+1}\right)^{1/2}.
\]
Each odd-degree multiplier of the cutoff converges to \eqref{eq:lambdaW}.
The even ones are zero.
The uniform bound and the orthogonal decomposition of $L^2$ give strong convergence.
For smooth functions the usual pointwise principal value agrees with this limit, by cancellation of the values on opposite sides of the great circle $x^\perp$.
For general $L^2$ inputs the principal-value notation in this paper means the $L^2$ realization just established.
\end{proof}

\begin{lemma}[Hemisphere potentials]\label{lem:profile}
For $z=p\cdot x\in(-1,1)$ and $-1\leq k\leq1$,
\begin{equation}\label{eq:profile}
 W_kh_p(x)=c_k\int_0^z(1-t^2)^{(k-1)/2}\dd t,
\end{equation}
where $c_k$ is as in \eqref{eq:knormintro} and $c_{-1}=1$.
In particular, $Wh_p(x)=\artanh(p\cdot x)$ almost everywhere.
The profile is strictly increasing, with hemisphere sign, and its $L^1$ norm is the expression in \eqref{eq:knormintro}.
\end{lemma}
\begin{proof}
It suffices to take $z\geq0$ by oddness.
If $0<t<1$, the latitude circle $x\cdot y=t$ has $p\cdot y$ distributed as $tz+\sqrt{1-t^2}\sqrt{1-z^2}\cos\phi$ with uniform $\phi$.
Its hemisphere average is therefore
\[
 T_th_p(x)=\frac2\pi\arcsin\left(\min\left\{1,\frac{tz}{\sqrt{1-t^2}\sqrt{1-z^2}}\right\}\right).
\]
As a function of $z$ this is absolutely continuous on compact subintervals of $[0,1)$, with derivative
\[
 \frac{2t\,\one_{\{t^2+z^2<1\}}}{\pi(1-z^2)\sqrt{1-t^2-z^2}}
\]
almost everywhere. Since $T_th_p=0$ at $z=0$ and its derivative is nonnegative, Tonelli's theorem gives for $k>-1$
\[
 \frac{\mathrm d}{\mathrm dz} W_kh_p(z)
 =\frac2{\pi(1-z^2)}\int_0^{\sqrt{1-z^2}}\frac{t^{k+1}}{\sqrt{1-z^2-t^2}}\dd t
 =c_k(1-z^2)^{(k-1)/2}.
\]
This proves \eqref{eq:profile}.
The endpoint follows from \eqref{eq:opconv} and pointwise convergence of this explicit expression at $|z|<1$.
Since $z$ is uniform on $[-1,1]$, the endpoint norm is $\int_0^1\artanh z\dd z=\log2$.
For $k>-1$, integrating the profile gives
\begin{align*}
 \norm{W_kh_p}_1&=c_k\int_0^1(1-t)(1-t^2)^{(k-1)/2}\dd t\\
 &=\frac{1}{k+1}-\frac{c_k}{k+1},
\end{align*}
by the beta integral.
\end{proof}

\section{Great circles and the harmonic logarithm}\label{sec:frame}
All statements below concerning an orthonormal frame use Haar probability measure on $\mathrm{SO}(3)$.
We denote a positively oriented frame by $(x,y,n)$, so that $y=n\times x$.
Conditionally on $n$, the point $x$ is uniform on $C_n=\Sph\cap n^\perp$.
Conditionally on $x$, the pair $(y,n)$ rotates uniformly in $x^\perp$.
Write $\sigma_1$ for probability arclength on a great circle.
On an oriented circle let $H$ be the circular Hilbert transform, with multipliers $-i\sgn(m)$ on $e^{im\theta}$ and zero on constants.
The symbol $H_n$ refers to this orientation on $C_n$.

Every $W_k$ annihilates even functions.
Replacing $f$ by its antipodally odd part $f_o(x)=(f(x)-f(-x))/2$ leaves $W_kf$ unchanged and preserves $|f_o|\leq1$.
If $f_o=h_p$ and $|f|\leq1$, the bounds on $f(x)$ and $f(-x)$ force $f=h_p$ almost everywhere.
We may therefore work with odd $f$ throughout the proof, without losing any equality cases.

For $v\in C_n$, define the semicircle transform
\begin{equation}\label{eq:A}
 A_nf(v)=\frac1\pi\int_{-\pi/2}^{\pi/2}f(\cos\gamma\,v+\sin\gamma\,n)\dd\gamma.
\end{equation}
It is well-defined for almost every frame for every $L^2$ function by Fubini and invariance of the uniform measure.
If $f$ is odd, then $A_nf$ is antipodally odd on its circle.
Jensen's inequality and rotational invariance give
\begin{equation}\label{eq:Acontract}
 \E_n\norm{A_nf}_{L^2(C_n)}^2\leq\norm{f}_{L^2(\sigma)}^2.
\end{equation}
Indeed, for fixed $\gamma$ the point $\cos\gamma\,v+\sin\gamma\,n$ is uniform on the sphere under Haar averaging.

\begin{lemma}[Orthogonal-circle factorization]\label{lem:factor}
For odd $f\in L^2(\Sph)$,
\begin{equation}\label{eq:factor}
 Wf(x)=\frac\pi2 H_n(A_nf)(y)
\end{equation}
for almost every oriented orthonormal frame $(x,y,n)$.
\end{lemma}
\begin{proof}
First let $f$ be smooth.
Parameterize $C_n$ by $v(\beta)$, where $x=v(\alpha)$ and $y=v(\alpha+\pi/2)$.
A point of the sphere has the form $q=\cos\gamma\,v(\beta)+\sin\gamma\,n$ with $-\pi/2<\gamma<\pi/2$.
Then
\[
 x\cdot q=\cos\gamma\cos(\alpha-\beta),\qquad
 \dd\sigma(q)=\frac{1}{4\pi}\cos\gamma\dd\gamma\dd\beta.
\]
The spherical Jacobian cancels the factor $\cos\gamma$ in the singular kernel. The remaining principal value is the circle convolution
\begin{equation}\label{eq:J}
 Wf(x)=\frac\pi2 J(A_nf)(\alpha),\qquad
 Ja(\alpha)=\frac1{2\pi}\PV\int_0^{2\pi}\frac{a(\beta)}{\cos(\alpha-\beta)}\dd\beta.
\end{equation}
To justify the cancellation in the principal value, pair $q$ with its reflection $R_xq=q-2(x\cdot q)x$ across $x^\perp$.
At fixed $\gamma$ this is the angular reflection $\beta\mapsto 2\alpha+\pi-\beta$.
The difference $f(q)-f(R_xq)$ is bounded by a constant times $|x\cdot q|$, uniformly for smooth $f$.
Thus the paired integral is absolutely convergent, and the cutoffs in the spherical variable and in the circular variable give the same limit by dominated convergence.
This proves \eqref{eq:J}.

For odd $m=2j+1>0$, the multiplier of $J$ is
\[
 \frac2\pi\int_0^{\pi/2}\frac{\cos(m\theta)}{\cos\theta}\dd\theta=(-1)^j.
\]
The identity follows from the case $m=1$ and the recurrence $\cos((m+2)\theta)+\cos(m\theta)=2\cos\theta\cos((m+1)\theta)$.
Negative modes have the same real multiplier as the corresponding positive modes.
On odd modes this is exactly the multiplier of $Ha(\alpha+\pi/2)$.
Thus \eqref{eq:factor} follows for smooth odd inputs.
The left side extends continuously from smooth inputs to odd $L^2$ as a function of the frame, by Lemma~\ref{lem:spectral}.
The right side does so by \eqref{eq:Acontract} and the Hilbert transform isometry on zero-mean functions.
Smooth approximation proves the assertion for general inputs.
\end{proof}

We now fix $x$ so that the value of $Wf(x)$ in the factorization stays constant.
\begin{lemma}[Conditional semicircle dominance]\label{lem:dominance}
Suppose that $f$ is odd and $|f|\leq1$.
For almost every $x\in\Sph$, conditionally on $x$ in a uniform frame, the random variable $|A_nf(y)|$ is stochastically dominated by a uniform random variable on $[0,1]$.
More precisely, it can be coupled with a uniform random variable $T$ so that $|A_nf(y)|\leq T$ almost surely.
For a hemisphere input, equality in this coupling holds for almost every $x$.
\end{lemma}
\begin{proof}
Fix $x$ for which the restriction of $f$ to the circle $C_x$ is odd and bounded almost everywhere.
Such $x$ form a full-measure set.
As $(y,n)$ rotates around $x$, the quantity $A_nf(y)$ is a sliding semicircle average of this one fixed circle restriction, say $F$.
In angular coordinates it is
\[
 a(\theta)=\frac1\pi\int_{\theta-\pi/2}^{\theta+\pi/2}F(t)\dd t.
\]
It is continuous and antipodally odd. Almost everywhere,
\begin{equation}\label{eq:derivative}
 a'(\theta)=\frac{F(\theta+\pi/2)-F(\theta-\pi/2)}\pi=\frac2\pi F(\theta+\pi/2),
\end{equation}
so it has Lipschitz constant at most $2/\pi$. By continuity and antipodal oddness, it has a zero $\theta_0$ and also a zero at $\theta_0+\pi$. Hence
\begin{equation}\label{eq:triangle}
 |a(\theta)|\leq T(\theta):=\frac2\pi\operatorname{dist}(\theta,\theta_0+\pi\mathbb Z).
\end{equation}
For uniform $\theta$ this triangular wave has the uniform distribution on $[0,1]$.
This establishes the conditional comparison.
A hemisphere restricts to a semicircle sign function on almost every great circle.
Its semicircle average is a signed triangular wave, so \eqref{eq:triangle} is then an equality.
Each comparison concerns one conditional integral, so no measurable selection of the zero is needed.
\end{proof}

\begin{proposition}[Harmonic logarithm on frame space]\label{prop:log}
For real odd $|f|\leq1$ and every $s\in\R$,
\begin{equation}\label{eq:logid}
 \E_{(x,y,n)}\log\left|\cos\left(\frac\pi2 A_nf(y)+i(Wf(x)-s)\right)\right|=\log\cosh s.
\end{equation}
The logarithm is integrable. Equivalently, with
\begin{equation}\label{eq:L}
 L_w(t)=\frac12\log\left(\frac{\cosh(2w)+\cos(\pi t)}2\right),\qquad 0\leq t\leq1,
\end{equation}
we have $\E_{(x,y,n)}L_{Wf(x)-s}(|A_nf(y)|)=\log\cosh s$.
\end{proposition}
\begin{proof}
For almost every $n$, let $a=A_nf$ on $C_n$.
It is odd, of mean zero, and $|a|\leq1$.
There is a holomorphic function $F_n$ on the unit disk $\D$, normalized by $F_n(0)=0$, whose real part is the Poisson extension of $a$ and whose imaginary part is the Poisson extension of $H_na$.
Explicitly, if $\widehat a(m)$ are the complex Fourier coefficients then
\[
 F_n(\zeta)=2\sum_{m\geq1}\widehat a(m)\zeta^m.
\]
Write $F_n(re^{i\theta})=a_r(\theta)+ib_r(\theta)$. The maximum principle gives $|a_r|<1$ for $r<1$, since $a$ has mean zero. Thus
\[
 G_{n,s}(\zeta)=\cos\left(\frac\pi2 F_n(\zeta)-is\right)
\]
has no zero in $\D$ because the zeros of the complex cosine have real part $\pi/2$ modulo $\pi$ and imaginary part zero.
Its logarithmic modulus is harmonic and the mean-value property gives, at each $0<r<1$,
\begin{equation}\label{eq:radiallog}
 \int_{C_n}\log|G_{n,s}(re^{i\theta})|\dd\sigma_1(\theta)=\log|G_{n,s}(0)|=\log\cosh s.
\end{equation}

We justify passage to the boundary after integration over $n$.
This step is needed because a harmonic logarithm need not preserve its mean under an uncontrolled boundary limit.
The identity $|\cos(u+iv)|^2=\cos^2u+\sinh^2v$ implies $|\cos(u+iv)|\leq\cosh v\leq e^{|v|}$ and, for $|u|<\pi/2$, $|\cos(u+iv)|\geq\cos u$.
Therefore, writing $\ell_r=\log|G_{n,s}(re^{i\theta})|$ and $v^+=\max(v,0)$, $v^-=\max(-v,0)$,
\begin{equation}\label{eq:logparts}
 \ell_r^+\leq |s|+\frac\pi2|b_r|,\qquad
 \ell_r^-\leq-\log\cos\left(\frac\pi2 a_r\right)\leq-\log(1-|a_r|).
\end{equation}
The last inequality follows from concavity of cosine on $[0,\pi/2]$.
By the $L^2$ contraction of the Poisson semigroup and the Hilbert transform isometry, the positive parts in \eqref{eq:logparts} are uniformly bounded in $L^2$ of the frame space.

For the negative parts, the extended-valued function $q(t)=[-\log(1-|t|)]^2$ is convex on $[-1,1]$. Jensen's inequality for Poisson averaging gives
\[
 \E_{n,\theta}q(a_r(\theta))\leq\E_{n,\theta}q(a(\theta)).
\]
By Lemma~\ref{lem:dominance} and invariance of the frame measure, the latter is bounded by
\[
 \int_0^1[-\log(1-t)]^2\dd t=2.
\]
In particular, the set $|a|=1$ has frame measure zero.
The positive and negative parts together give uniform $L^2$ bounds for $\ell_r$, hence uniform integrability.
The Poisson extensions $a_r,b_r$ converge in $L^2$ over frame space to $a,H_na$ respectively, by the usual circle Poisson convergence and dominated convergence in $n$.
The logarithm is continuous at the limiting arguments off the null set $|a|=1$, so $\ell_r$ converges in measure.
Uniform integrability now yields convergence in $L^1$.
Integrating \eqref{eq:radiallog} over $n$ and taking the limit gives the mean identity on the boundary.
At the boundary point $y$, Lemma~\ref{lem:factor} identifies $\frac\pi2 H_na(y)$ with $Wf(x)$.
This proves \eqref{eq:logid}.
The equivalent formula follows from the modulus identity for the complex cosine.
\end{proof}

\section{Proof of the endpoint theorem and equality classification}\label{sec:mainproof}
\begin{lemma}[The scalar logarithmic integral]\label{lem:scalar}
For $L_w$ defined by \eqref{eq:L} and every $w\in\R$,
\begin{equation}\label{eq:scalar}
 \int_0^1 L_w(t)\dd t=|w|-\log2.
\end{equation}
Also, $L_w(t)$ is strictly decreasing on $[0,1]$, with the value at $t=1,w=0$ understood as $-\infty$.
\end{lemma}
\begin{proof}
The monotonicity follows from strict decrease of $\cos(\pi t)$. Put $q=e^{-2|w|}$. Factorization gives
\[
 L_w(t)=|w|-\log2+\log|1+q e^{i\pi t}|.
\]
For $q<1$ the mean of the last logarithm over the whole circle is zero, either by its convergent Fourier series or by the mean-value property of a zero-free analytic function.
Its mean over the upper semicircle is the same by conjugation symmetry.
This gives \eqref{eq:scalar}.
For $q=1$, the remaining integral is $\int_0^1\log(2\cos(\pi t/2))\dd t=0$.
For instance, $\int_0^{\pi/2}\log\cos t\dd t=-(\pi/2)\log2$ follows by comparing it with the sine integral and using the double-angle formula.
The singularity is integrable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume first that $f$ is odd and $|f|\leq1$.
In the frame identity \eqref{eq:logid}, condition on $x$.
The quantity $w=Wf(x)-s$ is now fixed, whereas $|A_nf(y)|$ is dominated by the uniform law as in Lemma~\ref{lem:dominance}.
The monotonicity and integral formula of Lemma~\ref{lem:scalar} give
\begin{align*}
 \E_{(y,n)\mid x}L_{Wf(x)-s}(|A_nf(y)|)
 &\geq\int_0^1L_{Wf(x)-s}(t)\dd t\\
 &=|Wf(x)-s|-\log2.
\end{align*}
All integrals are justified by Proposition~\ref{prop:log} and Lemma~\ref{lem:scalar}. Averaging in $x$ and using \eqref{eq:logid} proves
\[
 \log\cosh s\geq \int_{\Sph}|Wf(x)-s|\dd\sigma(x)-\log2,
\]
which is \eqref{eq:main}.
For a hemisphere, the conditional comparison in Lemma~\ref{lem:dominance} is exact, hence equality holds.
This also follows from the explicit profile in Lemma~\ref{lem:profile}.

It remains to determine all equality cases.
Suppose equality holds at some finite $s$.
For almost every $x$ the conditional deficit is nonnegative and its average vanishes.
Therefore the conditional comparison must be an equality for almost every $x$.
With $a(\theta)$ and $T(\theta)$ as in \eqref{eq:triangle}, strict decrease of $L_w$ for finite $w$ implies $|a(\theta)|=T(\theta)$ almost everywhere on the circle.
Both functions are continuous, so equality holds everywhere.
On each of the two open intervals between antipodal zeros $a$ has a constant sign, and antipodal oddness makes these signs opposite.
It follows that $a$ is a signed triangular wave.
By \eqref{eq:derivative}, the restriction of $f$ to this circle is a semicircle sign function almost everywhere.

We now pass from this almost-every-circle statement to a global statement.
For $t\in(-1,1)$ define $C_f(t)$ by averaging $f(x)f(y)$ over a rotationally invariant pair of points with $x\cdot y=t$.
For any fixed $\alpha\in(0,\pi)$ one may sample this pair by choosing a uniform great circle, a uniform point on it and then rotating that point by $\alpha$ along the circle.
For a semicircle sign function, the fraction of angles at which the signs differ after rotation by $\alpha$ is $\alpha/\pi$.
Our equality condition thus gives
\begin{equation}\label{eq:corr}
 C_f(\cos\alpha)=1-\frac{2\alpha}{\pi},\qquad
 C_f(t)=\frac2\pi\arcsin t.
\end{equation}
These formulas are unaffected by null sets of the circle restrictions. Let
\[
 m_f=\int_{\Sph}xf(x)\dd\sigma(x)\in\R^3.
\]
Since the dot product of independent uniform spherical points is uniform on $[-1,1]$, \eqref{eq:corr} gives
\begin{align*}
 |m_f|^2&=\iint_{\Sph\times\Sph}(x\cdot y)f(x)f(y)\dd\sigma(x)\dd\sigma(y)\\
 &=\frac12\int_{-1}^1tC_f(t)\dd t
 =\frac1\pi\int_{-1}^1 t\arcsin t\dd t=\frac14.
\end{align*}
The last integral is evaluated by integration by parts. With $p=m_f/|m_f|$ we have
\[
 \frac12=\int_{\Sph}(p\cdot x)f(x)\dd\sigma(x)
 \leq\int_{\Sph}|p\cdot x|\dd\sigma(x)=\frac12.
\]
Since the pointwise difference is nonnegative and vanishes only when $f(x)=\sgn(p\cdot x)$ off the equator, this forces $f=h_p$ almost everywhere.
The reduction to the odd part in Section~\ref{sec:frame} now proves the inequality and all equality cases for general real $|f|\leq1$.
Setting $s=0$ completes the proof of \eqref{eq:sharpnorm}.
\end{proof}

\begin{corollary}[Bilinear equality]\label{cor:bilinear}
For real $|f|,|g|\leq1$, $\inner{f}{Wg}\leq\log2$. Equality holds if and only if $f=g=h_p$ almost everywhere for some $p\in\Sph$.
\end{corollary}
\begin{proof}
Use $\inner{f}{Wg}\leq\norm{Wg}_1$ and Theorem~\ref{thm:main}.
Equality first forces $g=h_p$, and then $f=\sgn(Wh_p)=h_p$ almost everywhere by Lemma~\ref{lem:profile}.
\end{proof}

\section{Convex order and sharp entropy inequalities}\label{sec:entropy}
For integrable real random variables $Z,V$ with equal means, convex order $Z\cx V$ means $\E\varphi(Z)\leq\E\varphi(V)$ for every convex $\varphi$ for which the expectations exist (allowing $+\infty$ on the right).
It is equivalent to the stop-loss inequalities $\E(Z-s)_+\leq\E(V-s)_+$ for all $s\in\R$.
Indeed, a piecewise-linear convex function is an affine function plus a nonnegative combination of $(z-s)_+$, and general convex functions follow by approximation by supporting affine functions.
Equivalently one may use $\E|Z-s|$ in place of $\E(Z-s)_+$, since $2(Z-s)_+=|Z-s|+Z-s$.

\begin{proof}[Proof of Theorem~\ref{thm:convexintro}]
All outputs $Wf$ are odd and have mean zero.
By Lemma~\ref{lem:profile}, $Wh_p(X)$ has the law of $V=\artanh U$, $U$ uniform on $[-1,1]$.
This law has density $\frac12\operatorname{sech}^2 v$ and is symmetric.
Its shifted absolute moment is
\begin{equation}\label{eq:logistic}
 \E|V-s|=\log(2\cosh s).
\end{equation}
For example, its derivative in $s$ is $2\Pp(V\leq s)-1=\tanh s$, and its value at zero is $\log2$.
Thus \eqref{eq:main} is exactly the family of shifted absolute moment comparisons for convex order, proving \eqref{eq:cxintro}.
If $f$ is not a hemisphere, the stop-loss comparisons are strict at every finite threshold.

Self-adjointness and $L^1$ duality give
\begin{equation}\label{eq:dualentropy}
 \norm{W\one_E}_1=\sup_{|f|\leq1}\int_E Wf\dd\sigma.
\end{equation}
For $m\in(0,1)$ and $s\in\R$,
\begin{align*}
 \int_E Wf\dd\sigma&\leq ms+\int_{\Sph}(Wf-s)_+\dd\sigma\\
 &\leq ms+\frac12[\log(2\cosh s)-s].
\end{align*}
Choose $s=\frac12\log((1-m)/m)=\artanh(1-2m)$.
The resulting expression is $\frac12\Hb(m)$, proving \eqref{eq:entintro}.
If $E$ is the cap $C_m(p)=\{x:p\cdot x>1-2m\}$, taking $f=h_p$ in \eqref{eq:dualentropy} attains the bound, because the cap is the upper-level set of $Wh_p$ at threshold $s$.
Conversely, if equality holds, the supremum in \eqref{eq:dualentropy} is attained by $f=\sgn(W\one_E)$ with arbitrary bounded values on the zero set.
Equality in the shifted inequality forces this $f$ to be a hemisphere by Theorem~\ref{thm:main}.
Equality in the first inequality then forces $E$ to coincide with the upper-level set of $Wh_p$ at threshold $s$ (the threshold level set has measure zero).
This is a spherical cap.
The cases $m=0,1$ are trivial, as $W$ annihilates constants.
\end{proof}

We record two related consequences for later use. If $|f|\leq1$ and $E$ has area $m$, convex order applied to $(|z|-s)_+$ for $s\geq0$ yields
\begin{equation}\label{eq:absentropy}
 \int_E|Wf|\dd\sigma\leq \int_{1-m}^1\artanh t\dd t=\Hb(m/2).
\end{equation}
Indeed $|V|$ has the law of $\artanh U_+$ for uniform $U_+\in[0,1]$, and one chooses the threshold $\artanh(1-m)$ for $m>0$. Further, for $t\geq1$,
\begin{equation}\label{eq:tail}
 \sigma(|Wf|>t)\leq \E(|Wf|-(t-1))_+\leq\log(1+e^{-2(t-1)})\leq e^{-2(t-1)}.
\end{equation}
The identity for the middle bound follows from symmetry of the law of $Wf$ and \eqref{eq:main}.
Both estimates are valid without any regularity assumption on $f$.

\section{Poisson mixtures and the full family of odd power kernels}\label{sec:interpolation}
We transfer the endpoint comparison to $-1<k<1$ by smoothing the output of $W$ with a positive mixture of Poisson operators.

Let $\mathcal P_r$, $0<r<1$, be the spherical Poisson operator with kernel
\begin{equation}\label{eq:poisson}
 p_r(t)=\frac{1-r^2}{(1-2rt+r^2)^{3/2}},\qquad -1\leq t\leq1.
\end{equation}
The Legendre generating function and its derivative give $p_r(t)=\sum_{l\geq0}(2l+1)r^l L_l(t)$, so $\mathcal P_r$ has degree-$l$ multiplier $r^l$.
Its kernel is positive, strictly increasing in $t$, and has integral one.
In particular, $\norm{\mathcal P_r/r}_{2\to2}\leq1$ on the odd subspace.

\begin{lemma}[Positive smoothing factorization]\label{lem:beta}
For $-1<k<1$, let $X_k,Y_k$ be independent beta variables with parameters
\[
 X_k\sim\operatorname{Beta}\bigl((1-k)/2,(k+1)/2\bigr),\qquad
 Y_k\sim\operatorname{Beta}\bigl(3/2,(k+1)/2\bigr).
\]
Put $r_k=\sqrt{X_kY_k}$. Then, on odd $L^2(\Sph)$,
\begin{equation}\label{eq:betafactor}
 W_k=\frac1{k+2}\E\left[\frac{\mathcal P_{r_k}}{r_k}\right]W.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:lambda}--\eqref{eq:lambdaW}, the ratio of the odd-degree multipliers is
\[
 \frac{\lambda_{2n+1}(k)}{\lambda_{2n+1}}=\frac1{k+2}\frac{((1-k)/2)_n}{(1)_n}\frac{(3/2)_n}{((k+4)/2)_n}.
\]
The $n$th moment of a $\operatorname{Beta}(a,b)$ variable is $(a)_n/(a+b)_n$ by direct integration of its density.
Hence this ratio is $\E r_k^{2n}/(k+2)$, which is the multiplier of the operator in \eqref{eq:betafactor} preceding $W$.
The expectation exists on odd $L^2$ by the uniform norm bound for $\mathcal P_r/r$.
No integrability of $1/r_k$ on the entire $L^2$ space is assumed.
This proves the operator identity.
\end{proof}

We include the rearrangement argument used below to make the comparison independent of any assertion about equality in a rearrangement theorem.
For real integrable $u$ let $u^*$ be its spherical decreasing rearrangement about a fixed pole $p$ (a nondecreasing function of $p\cdot x$ equidistributed with $u$).
Write $C_m=C_m(p)$ for the cap of area $m$.
The basic spherical rearrangement inequality is due to Baernstein and Taylor \cite{BaernsteinTaylor}.
We use polarization to prove the form needed here.

\begin{lemma}[Spherical rearrangement]\label{lem:rearrangement}
If $K:[-1,1]\to\R$ is bounded and nondecreasing, then for real integrable $u,v$,
\begin{equation}\label{eq:rearrange}
 \iint u(x)K(x\cdot y)v(y)\dd\sigma(x)\dd\sigma(y)
 \leq \iint u^*(x)K(x\cdot y)v^*(y)\dd\sigma(x)\dd\sigma(y).
\end{equation}
The same holds for a nondecreasing kernel bounded below and integrable with respect to $\dd t/2$ when $u,v$ are bounded.
\end{lemma}
\begin{proof}
First suppose that $u,v$ are Lipschitz.
For a hemisphere $D=\{x:x\cdot e\geq0\}$ with $p\cdot e>0$, let $R_e$ denote reflection in $e^\perp$.
Polarize each function by placing the larger of its two values at $x,R_ex$ in $D$ and the smaller in $-D$.
For $x,y\in D$, $x\cdot y\geq x\cdot R_ey$, and the sum of the four contributions at $x,R_ex,y,R_ey$ cannot decrease when both pairs are sorted in the same direction.
Expanding the four terms shows that for fixed pair sums the only variable contribution is a nonnegative multiple of $(u(x)-u(R_ex))(v(y)-v(R_ey))$, and sorting replaces it by its absolute value.
Integrating over $D\times D$ proves that simultaneous polarization does not decrease the bilinear integral.

The iterated simultaneous polarizations of $(u,v)$ preserve their distributions, uniform bounds and Lipschitz constants.
The latter follows from the max/min definition within each closed hemisphere and by splitting a shortest geodesic at its intersection with the reflection boundary if the two points are on opposite sides.
Their closure in the uniform norm is compact by Arzel\`a--Ascoli.
In this compact closure maximize the moment $\int (u+v)(p\cdot x)\dd\sigma(x)$.
Polarization is continuous in the uniform norm, so this closure is invariant under every such polarization.
Polarizing strictly increases the moment unless both functions are already polarized, because $p\cdot x-p\cdot R_ex>0$ in the interior of $D$.
The maximizing pair is therefore polarized for every $e$ with $p\cdot e>0$.
If $p\cdot x>p\cdot y$, reflection with $e=(x-y)/|x-y|$ interchanges $x,y$ and places $x$ in $D$.
Thus both maximizing functions are nondecreasing in $p\cdot x$ and, by continuity, constant on each latitude.
Equimeasurability identifies the maximizing pair with $(u^*,v^*)$.
Since every element of the closure has bilinear integral no smaller than the initial pair, \eqref{eq:rearrange} follows.

For integrable functions, approximate by bounded Lipschitz functions in $L^1$.
Spherical rearrangement is an $L^1$ contraction.
For bounded functions this follows by integrating the differences of superlevel-set indicators, since concentric caps are nested and the measure of their symmetric difference equals the absolute difference of their areas.
Truncation gives the general case.
The bounded kernel allows passage to the limit in both bilinear integrals.
Finally, if the kernel is bounded below and integrable, truncate it from above.
For bounded $u,v$, dominated convergence applies because its spherical integral equals its integral against $\dd t/2$.
This proves the last assertion.
\end{proof}

\begin{lemma}[Strictness under increasing smoothing]\label{lem:strictsmooth}
Suppose $u,v\in L^2(\Sph)$ have mean zero, $v=v^*$, and
\begin{equation}\label{eq:capdom}
 \int_{C_m}u^*\dd\sigma\leq\int_{C_m}v\dd\sigma\qquad(0<m<1).
\end{equation}
For every $0<r<1$ and every $E$ of measure $m\in(0,1)$,
\begin{equation}\label{eq:smoothdom}
 \int_E\mathcal P_ru\dd\sigma\leq\int_{C_m}\mathcal P_rv\dd\sigma.
\end{equation}
If all inequalities in \eqref{eq:capdom} are strict, then \eqref{eq:smoothdom} is strict.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:rearrangement} gives $\int_E\mathcal P_ru\leq\int_{C_m}\mathcal P_ru^*=\int u^*\mathcal P_r\one_{C_m}$.
The function $q=\mathcal P_r\one_{C_m}$ is rotationally symmetric about $p$ and nondecreasing in $p\cdot x$.
It is in fact strictly increasing.
To see this, take $x,x'$ with $p\cdot x'>p\cdot x$, and reflect across the plane normal to $(x'-x)/|x'-x|$ to interchange them.
In the half containing $x'$, the kernel difference $p_r(x'\cdot y)-p_r(x\cdot y)$ is strictly positive in the interior, while the reflected cap indicators have nonnegative difference.
The latter difference is positive on a set of positive measure.
Otherwise the cap would be invariant under a reflection moving its pole, which is impossible for $0<m<1$ (its first moment is a positive multiple of $p$).
Pairing reflected points gives $q(x')>q(x)$.

For any real bounded nondecreasing function of latitude $q$, integration of its superlevel-set indicators gives $\int q u^*\leq\int q v$ by \eqref{eq:capdom} and equality of means.
One subtracts the minimum of $q$ first.
Here $q$ is bounded, continuous and strictly increasing.
Its superlevel sets have measures strictly between zero and one for a set of levels of positive length.
If \eqref{eq:capdom} is everywhere strict, this last inequality is strict.
This proves \eqref{eq:smoothdom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kintro}]
The endpoint follows from Theorems~\ref{thm:main} and~\ref{thm:convexintro}.
Fix $-1<k<1$ and let $u=Wf$, $v=Wh_p$ with $|f|\leq1$.
To see \eqref{eq:capdom} for any $0<m<1$, take $s=\artanh(1-2m)$ and use $\int_{C_m}u^*\leq ms+\int(u-s)_+\leq\int_{C_m}v$.
If $f$ is not a hemisphere, the second inequality is strict by Theorem~\ref{thm:main}.
Apply Lemma~\ref{lem:strictsmooth} to each $r_k$ in \eqref{eq:betafactor} and integrate, using boundedness on odd $L^2$ to justify the expectation.
Thus for every $E$ of area $m$,
\begin{equation}\label{eq:kcapdom}
 \int_E W_kf\dd\sigma\leq\int_{C_m}W_kh_p\dd\sigma,
\end{equation}
strictly if $f$ is not a hemisphere and $0<m<1$.
Since the profile $W_kh_p$ is increasing by Lemma~\ref{lem:profile}, this proves the claimed convex order.
Indeed, one obtains the stop-loss inequality by taking a superlevel set of $W_kf$ as $E$ in \eqref{eq:kcapdom}.
To get the norm, use the oddness of $W_kf$ and take $E$ of area $1/2$ containing its positive set and excluding its negative set (splitting the zero set if necessary).
Then $\norm{W_kf}_1=2\int_E W_kf\dd\sigma$, and \eqref{eq:kcapdom} gives the sharp bound and strictness.

For $k=1$, the formula $W_1f(x)=x\cdot m_f$ is immediate.
We have $|m_f|\leq1/2$ with equality only for a hemisphere by the first-moment argument in the proof of Theorem~\ref{thm:main}.
The law of $x\cdot m_f$ is a centered uniform law on $[-|m_f|,|m_f|]$, which is convex-order dominated by that with $|m_f|=1/2$ (averaging the convex function at opposite arguments gives a nondecreasing function of the absolute argument).
Its norm is $|m_f|/2\leq1/4$, with the same equality case.
Finally Lemma~\ref{lem:profile} supplies the exact formula \eqref{eq:knormintro} for all $k$.
\end{proof}

\begin{corollary}[Cap comparison for every $k$]\label{cor:kentropy}
For every measurable $E$ of area $m$ and $-1\leq k\leq1$,
\[
 \norm{W_k\one_E}_1\leq\norm{W_k\one_{C_m(p)}}_1
 =\int_{C_m(p)}W_kh_p\dd\sigma.
\]
For $0<m<1$ the equality sets are precisely the caps.
\end{corollary}
\begin{proof}
For $-1<k<1$ apply \eqref{eq:kcapdom} to the dual expression $\sup_{|f|\leq1}\int_E W_kf$.
Choosing $E=C_m(p)$ and $f=h_p$ proves sharpness.
If equality holds for an arbitrary $E$, choose an attaining dual sign of $W_k\one_E$.
Strictness in \eqref{eq:kcapdom} forces it to be a hemisphere.
The strict increase of its profile forces $E$ to be the corresponding cap by the elementary upper-level-set maximizing property.
At $k=-1$ the same argument is Theorem~\ref{thm:convexintro}.
At $k=1$, $\norm{W_1\one_E}_1=\frac12|\int_E x\dd\sigma|$, whose maximum at fixed area is attained only by the cap, by maximizing the integral of $p\cdot x$ for the moment direction $p$.
\end{proof}

\section{Consequences for the Grothendieck ratio}\label{sec:kg}
For a bounded self-adjoint operator $A$ on real $L^2(\Sph)$ with degree-one eigenvalue one, write $N(A)=\norm{A}_{\infty\to1}$.
There is a simple reduction from the continuous operator to the finite-dimensional ratio \eqref{eq:kgdef}.
\begin{lemma}[Finite matrix reduction]\label{lem:matrix}
If $A x_j=x_j$ for the three coordinate functions $x_j$, then
\begin{equation}\label{eq:ratio}
 \KG\geq\frac{1}{N(A)}.
\end{equation}
If in addition $\norm{A}_{2\to2}=1$, its continuous three-dimensional vector optimum is exactly one.
\end{lemma}
\begin{proof}
Choose a finite measurable partition $\{E_i\}$ of $\Sph$ into nonempty cells of diameter at most $\eta$, with $p_i\in E_i$.
Form $M_{ij}=\inner{\one_{E_i}}{A\one_{E_j}}$.
Sign assignments correspond to functions constant on each cell, so $C(M)\leq N(A)$.
Assign $p_i$ to cell $E_i$ on both sides and write $v(x)=p_i$ on $E_i$.
Since $\sum_j\norm{v_j}_2^2=1$ and $(I-A)x_j=0$, self-adjointness gives
\begin{align}
 1-\sum_{j=1}^3\inner{v_j}{Av_j}
 &=\sum_{j=1}^3\inner{v_j-x_j}{(I-A)(v_j-x_j)}\notag\\
 &\leq(1+\norm{A}_{2\to2})\eta^2.\label{eq:mesh}
\end{align}
Here $\sum_j\inner{v_j}{Av_j}$ is the vector score of the assignment. Taking $\eta\downarrow0$ proves \eqref{eq:ratio}.

For any measurable vector-valued functions $u,v$ with values in $\Sph$,
\[
 \sum_{j=1}^3\inner{u_j}{Av_j}\leq\norm{A}_{2\to2}\norm{u}_{L^2(\sigma;\R^3)}\norm{v}_{L^2(\sigma;\R^3)}=1
\]
if $\norm{A}_{2\to2}=1$. The coordinate functions attain one.
\end{proof}

\subsection{The obstruction in degree one}
Theorem~\ref{thm:main} and Lemma~\ref{lem:matrix} give $\KG\geq1/\log2$.
The analytic supplement \cite{Supplement}, as summarized in \cite[Section~14]{Marseille}, characterizes equality in this lower bound in terms of a probability law on sign pairs $(f,g)$.
The required conditions are
\begin{equation}\label{eq:law}
 \inner{f}{Wg}=\log2\quad\text{almost surely},\qquad
 \E\inner{f}{P_lg}=(\log2)\one_{\{l=1\}}\quad(l\geq0).
\end{equation}
Under the norm identity \eqref{eq:sharpnorm}, the criterion equates existence of such a law with $\KG=1/\log2$.

\begin{corollary}\label{cor:law}
No probability law satisfies \eqref{eq:law}, even if the sign pairs are replaced by arbitrary real responses bounded by one.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:bilinear}, almost every pair is $(h_p,h_p)$ for some common pole.
For $m_f=\int xf(x)\dd\sigma(x)$ we have $P_1f(x)=3x\cdot m_f$.
Since $m_{h_p}=p/2$,
\begin{equation}\label{eq:firstpair}
 \inner{h_p}{P_1h_p}=3|m_{h_p}|^2=\frac34.
\end{equation}
Averaging over the poles leaves $3/4$ unchanged, contradicting the degree-one requirement in \eqref{eq:law}.
\end{proof}

\subsection{A direct perturbation}
We give a proof of strictness independent of the criterion.
In the direction $V=W-P_1$, the value $\log2-3/4$ is the same at every maximizing pair.
This gives a two-sided derivative.

\begin{proposition}[First variation]\label{prop:variation}
For $A_\varepsilon=W+\varepsilon V$ we have
\begin{equation}\label{eq:variation}
 N(A_\varepsilon)=\log2+\varepsilon(\log2-3/4)+o(|\varepsilon|)
 \qquad(\varepsilon\to0).
\end{equation}
\end{proposition}
\begin{proof}
The set $\mathcal K=\{f\in L^2(\Sph): |f|\leq1\}$ is weakly compact, being closed, bounded and convex.
For a compact operator $T$, the pairing $(f,g)\mapsto\inner{f}{Tg}$ is jointly weakly sequentially continuous on $\mathcal K^2$.
Indeed, weak convergence of $g$ implies strong convergence of $Tg$.
Thus the compact operators $A_\varepsilon$ admit maximizing pairs $(f_\varepsilon,g_\varepsilon)$ in $\mathcal K^2$.
We may maximize the signed pairing because $\mathcal K$ is symmetric.

As $\varepsilon\to0$, $N(A_\varepsilon)\to N(W)$ by the triangle inequality.
Every sequence of maximizing pairs with $\varepsilon\to0$ has a weakly convergent subsequence whose limit maximizes the pairing for $W$.
By Corollary~\ref{cor:bilinear} and \eqref{eq:firstpair}, all such limits give the same pairing with $V$.
Compactness of $V$ therefore implies
\[
 \inner{f_\varepsilon}{Vg_\varepsilon}\longrightarrow b:=\log2-3/4.
\]
Testing $A_\varepsilon$ on a hemisphere pair and bounding its $W$ term by $\log2$ at a maximizing pair gives
\[
 0\leq N(A_\varepsilon)-\log2-\varepsilon b
 \leq|\varepsilon|\,|\inner{f_\varepsilon}{Vg_\varepsilon}-b|.
\]
This proves \eqref{eq:variation}.
\end{proof}

By Lemma~\ref{lem:spectral}, the degree-one multiplier stays equal to one.
The remaining multipliers have absolute value at most $(1+\varepsilon)2/3\leq1$ for $0\leq\varepsilon\leq1/2$.
Thus the vector optimum stays at one by Lemma~\ref{lem:matrix}.
Proposition~\ref{prop:variation} gives $N(A_\varepsilon)<\log2$ for all sufficiently small $\varepsilon>0$, and \eqref{eq:ratio} yields $\KG>1/\log2$.
This also excludes $W$ as an extremal operator.

On the other side of zero the hemisphere line is exact. Indeed $|m_f|\leq1/2$ by testing along the direction of $m_f$, so $N(P_1)=3/4$ by \eqref{eq:firstpair}. For $-1\leq\eps\leq0$, $A_\eps$ is a convex combination of $W$ and $P_1$. Aligned hemispheres maximize both terms, giving $N(A_\eps)=\lineH(\eps)$. Together with \eqref{sharp} this shows that the common first derivative at zero does not extend to a two-sided second-order Taylor expansion.

\section{A probability kernel from the shifted inequality}\label{sec:kernel}
In the proof of Theorem~\ref{thm:main} we averaged a logarithm for each fixed shift. We now keep its conditional derivative as a function of the shift. The essential point is monotonicity after the circle average. The individual derivatives need not be monotone.

Return to the frame of Section~\ref{sec:frame}. Use the odd part of $f$ and rescale the semicircle average by writing
\begin{equation}\label{eq:ab}
 a=\tfrac\pi2 A_nf(y),\qquad b=Wf(x),\qquad F=a+ib .
\end{equation}
The variable $F$ is the boundary value of $(\pi/2)F_n$ from Proposition~\ref{prop:log} at fixed $n$. At fixed $x$, \eqref{eq:derivative} gives $|a'|\leq1$. Thus $|a|$ is dominated by the uniform law on $[0,\pi/2]$. We need a little more information about this comparison.

\begin{lemma}\label{slide}
At almost every $x$, put $M=\max |a|$ on the frame circle. The conditional law of $|a|$ contains the measure
\begin{equation}\label{dom}
 \frac2\pi\ind_{[0,M]}(s)\dd s .
\end{equation}
The remaining mass $1-2M/\pi$ is supported on $[0,M]$.
\end{lemma}
\begin{proof}
On a half-period starting at a zero, $|a|$ travels from zero to $M$ and back. It crosses each interval in $[0,M]$ twice at speed at most one. This proves the measure inequality first on intervals, then on open sets and by regularity on Borel sets.
\end{proof}

\subsection{The conditional law}
Keep $x$ fixed. For $w\ne0$ put
\begin{equation}\label{C}
 C_x(w)=\E\left[\frac{\sinh(2w)}{\cosh(2w)+\cos(2a)}\,\middle|\,x\right],
 \qquad C_x(0)=0 .
\end{equation}
The integrand is the imaginary part of $\tan(a+iw)$. For $w>0$ it is increasing in $|a|$, and its uniform mean is one by differentiation of \eqref{eq:scalar} after rescaling. Thus $\tanh w\leq C_x(w)\leq1$. The function is odd.

\begin{lemma}\label{monotone}
For almost every $x$, $C_x$ is nondecreasing on the real line.
\end{lemma}
\begin{proof}
For $w>0$ write $u=\cosh(2w)>1$, $c=\cos(2M)$ with $M$ as in Lemma~\ref{slide}. Half the derivative of the integrand in \eqref{C} is
\[
 R_u(z)=\frac{1+uz}{(u+z)^2},\qquad z=\cos(2a)\in[c,1].
\]
If $1+uc\geq0$ the claim follows. Otherwise $R_u$ is increasing wherever negative, so its minimum is at $c$. Use this minimum for the residual mass in \eqref{dom}. Integrate the uniform component exactly by differentiating $\sin(2s)/(u+\cos(2s))$ in $s$. We obtain
\[
 \tfrac12C'_x(w)\geq\frac{\sin(2M)}{\pi(u+c)}
 +\frac{(\pi-2M)(1+uc)}{\pi(u+c)^2}.
\]
For $r=\pi-2M$, the numerator over the common denominator equals
$u(\sin r-r\cos r)+r-\sin r\cos r$. Both brackets vanish at zero and have nonnegative derivatives on $[0,\pi]$. Oddness and the sign on the positive axis complete the proof.
\end{proof}

There is consequently a symmetric random variable $\xi$ given $X=x$ with
$\E[\sgn(w+\xi)\mid X=x]=C_x(w)$, where $\sgn(0)=0$ in this identity. Take the right-continuous version of $(1+C_x)/2$ as its distribution function. The only possible jump is at zero, where symmetry gives the stated convention. Right limits along rationals give a measurable kernel. The tails are integrable since $C_x(w)\geq\tanh w$ for $w>0$. Put
\begin{equation}\label{HT}
 H=b+\xi,\qquad T=\tanh H.
\end{equation}
In particular $\E[H\mid X]=Wf(X)$. The law of $(X,T)$ is invariant under simultaneous negation, since the conditional law of $|a|$ is unchanged at the antipode and $b$ is odd.

\subsection{Changing the conditioning axis}
\begin{proof}[Completion of the proof of Theorem~\ref{coupling}]
For real $h$ average $\tan(\rho F-ih)$, $0<\rho<1$, at fixed $n$. This is a bounded analytic function on the disk and its mean is $-i\tanh h$. At fixed $x$ the conditional mean of its imaginary part is bounded in magnitude by one, by the comparison used in \eqref{C} with $\rho|a|$ in place of $|a|$. For $h$ outside the at most countable set of atoms of $b$, let $\rho\uparrow1$. Conditional integration followed by bounded convergence yields
\[
 \E\sgn(H-h)=-\tanh h .
\]
Taking one-sided limits from this dense set excludes atoms of $H$ and proves the formula for every $h$. Hence $T$ is uniform.

Let $g\in\Pol_N(\Sph)$ and define $A_g(h)=\E[g(X)\sgn(H-h)]$. For fixed $n$, the restriction of $g$ has frequencies from $-N$ to $N$. Only the first $N$ analytic frequencies and the constant of $\tan(\rho F-ih)$ contribute to the mean against $g$. These are the coefficients through order $N$ of
\begin{equation}\label{taylor}
 \sum_{j=0}^N\frac{\tan^{(j)}(-ih)}{j!}\rho^j F^j .
\end{equation}
Here the calculation is at the disk origin, where $F$ vanishes. It requires no convergence of a Taylor series in the boundary values of $F$. The first $N$ coefficients of $F$ are uniformly bounded in $n$ by the bound on its real part and its zero constant term. The coefficients of the bounded composition are obtained by radial convergence. Since $\tan'=1+\tan^2$, the derivative of order $j$ at $-ih$ is a polynomial of degree at most $j+1$ in $-i\tanh h$. Averaging these finitely many coefficients and taking imaginary parts proves that $A_g(h)$ is a polynomial of degree at most $N+1$ in $t=\tanh h$, first away from the atoms of $b$ and then everywhere by continuity.

Finally,
\begin{equation}\label{deriv}
 A_g(\atanh t)=\frac12\int_{-1}^1 K_fg(s)\sgn(s-t)\dd s,\quad
 K_fg(t)=-\frac{\dd}{\dd t} A_g(\atanh t)\quad\text{a.e.}
\end{equation}
For $g(X)=X$ the linear term in \eqref{taylor} gives $A_X(h)=\sech^2(h)m_f$, since $W$ is self-adjoint and fixes the coordinates. Differentiation proves \eqref{regress}. The construction uses only the odd part of $f$, which preserves $m_f$ as well as $Wf$.
\end{proof}

\begin{corollary}[One polynomial response]\label{polyred}
For $N\geq1$ let $B_N$ be the supremum of $\ip{Wf}{g}$ over $|f|,|g|\leq1$ with $g\in\Pol_N(\Sph)$. Then
\begin{equation}\label{BN}
 B_N=\max_{\substack{p\in\Pol_N([-1,1])\\ |p|\leq1}}
 \frac12\int_{-1}^1p(t)\atanh t\dd t .
\end{equation}
\end{corollary}
\begin{proof}
The pairing equals $\E[H g(X)]=\E[H K_fg(T)]$. Conditional expectation is positive, preserves constants and contracts $L^\infty$. Its polynomial representative is therefore bounded by one everywhere. Conversely $f=h_e$, $g(x)=p(e\cdot x)$ attain the scalar integral. The scalar feasible set is compact in finite dimension.
\end{proof}
The restriction here is on the bounded function $g$ itself. Taking a sign of a spherical polynomial generally introduces infinitely many degrees.

\section{Quantitative rigidity for pairs of responses}\label{sec:def}
A pair nearly attaining the norm of $W$ must satisfy two conditions. Each first moment must have length close to $1/2$, and their directions must nearly agree. We derive an estimate that accounts for both effects with a single deficit. For $|f|,|g|\leq1$ put
\begin{equation}\label{loss}
 \delta=L-\ip{Wf}{g},\qquad c_1=\ip{f}{P_1g}=3m_f\cdot m_g,\qquad
 x_f=\tfrac12-2|m_f|^2 .
\end{equation}
The quantities $x_f,x_g$ lie in $[0,1/2]$. Writing $\bar x=(x_f+x_g)/2$ and $D_0=|m_f-m_g|^2$ gives
\begin{equation}\label{two}
 \tfrac34-c_1=\tfrac32(\bar x+D_0).
\end{equation}
For a bilinear inequality involving $W$ and $P_1$ it suffices to consider odd signs. Take odd parts, then represent each bounded odd function as an average of odd signs by thresholding on one representative hemisphere and extending antipodally. Use independent thresholds on the two sides. Equivalently, in a norm maximization one may take successive best signs on the two sides.

\subsection{The conditional deficit}
Use the variables $a,b$ in \eqref{eq:ab} for an odd sign $f$. For $0\leq t\leq\pi/2$ let
\begin{align}
 \Delta_x(t)&=1-2t/\pi-\Pp(|a|>t\mid x),\qquad
 d_{k,x}=\E[\cos(2ka)\mid x],\label{dk}\\
 D_x(w)&=\int_0^{\pi/2}
 \frac{\sin(2t)\Delta_x(t)}{\cosh(2w)+\cos(2t)}\dd t .\label{Dx}
\end{align}
Here $\Delta_x$ is nonnegative by Lemma~\ref{lem:dominance}. Put $d=\E d_{1,X}$ and $e=\E d_{2,X}$, with dependence on $f$ understood. Integrating the difference of the two survival functions against the derivative of the cosine gives
\begin{equation}\label{mom}
 d_{1,x}=2\int_0^{\pi/2}\sin(2t)\Delta_x(t)\dd t,\qquad
 d_{2,x}=8\int_0^{\pi/2}\cos(2t)\sin(2t)\Delta_x(t)\dd t .
\end{equation}
In particular $|e|\leq4d$. The first cosine moment controls the loss of degree one through the inequality
\begin{equation}\label{firstcircle}
 d\geq x_f .
\end{equation}
Appendix~\ref{app:circle} expresses $d-x_f$ as an average of two nonnegative remainders. The first frequency suffices for stability and the quadratic coefficient. We use the second frequency for the cubic coefficient and the finite perturbation in Section~\ref{sec:tilt}. A complementary identity for $W^2$ appears in Appendix~\ref{app:square}.

Let $H$ be the conditional variable of Section~\ref{sec:kernel}. For any bounded measurable $h=h(X)$ we have
\begin{equation}\label{absolute}
 \E[|H-h|\mid X=x]=|b-h|+D_x(b-h).
\end{equation}
Indeed for $z>0$ the derivative of $\E[|z+\xi|\mid X=x]$ is $C_x(z)$. Integrating \eqref{C} by parts against the survival difference gives $C_x(z)=1+D'_x(z)$, since the uniform comparison integral is one. Both $\E[|z+\xi|\mid X=x]-z$ and $D_x(z)$ tend to zero as $z\to\infty$ by integrability, symmetry and \eqref{Dx}. This proves the identity for positive arguments. Evenness and monotone convergence in \eqref{Dx} at zero give the full assertion.

\subsection{Shifting in the direction of the moment difference}
For $w\in\R^3$ let
\[
 h=w\cdot X,\quad s=|w|,\quad u=2m_f,\quad l=u\cdot w,\qquad
 R(w)=\E\big[|H-h|-|H|+h\sgn H\big].
\]
The cost $R(w)$ is paid only where the shift crosses zero. Since $|H|\geq|T|$ and their signs coincide, we have
\begin{equation}\label{rough}
 0\leq R(w)\leq 2\E(s-|T|)_+\leq s^2.
\end{equation}
We use $R$ for the coupling associated with the first response in each ordered pair.

\begin{lemma}[Linear shift]\label{linear}
For $s\leq0.042$ and $\alpha\geq0$,
\begin{equation}\label{shiftlemma}
 \delta\geq(m_f-m_g)\cdot w-R(w)+\alpha d
 -\frac{\alpha^2}{2}\big(1-2l+2.1s^2+e/4\big).
\end{equation}
\end{lemma}
\begin{proof}
The regression formula \eqref{regress} gives $\E[X\sgn H]=m_f$. Substitution of \eqref{absolute} in $\E[bg(X)]\leq\E|b-h|+\E[hg(X)]$, using $\E|H|=L$, gives
\[
 \delta\geq (m_f-m_g)\cdot w-R(w)+\E D_X(b-h).
\]
We bound the last term using the conditional tails. For each fixed $x$ outside a null set,
\[
 \lim_{z\to\infty}e^{2z}\Pp(\pm H>z\mid X=x)=e^{\pm2b}d_{1,x}.
\]
For example the upper tail, for $z>b$, is $(1-C_x(z-b))/2$. Expand \eqref{C} at infinity, uniformly in $a$. On the other hand uniformity of $T$ and \eqref{regress} imply
\[
 \lim_{z\to\infty} e^{2z}\Pp(\pm H>z)=1,\quad
 \lim_{z\to\infty} e^{2z}\E[X\ind_{\{\pm H>z\}}]=\pm u .
\]
Since $e^{\mp2h}\leq1\mp2h+2.1s^2$ for $s\leq0.042$ by the exponential series, apply Fatou's lemma to each conditional tail with the latter positive weight. Averaging the two results gives
\begin{equation}\label{fatou}
 \E[\cosh(2(b-h))d_{1,X}]\leq1-2l+2.1s^2 .
\end{equation}
This argument allows loss of mass in the conditional limit.

In \eqref{Dx} take $z=\cosh(2(b-h))+\cos(2t)$ and use $1/z\geq2\alpha-\alpha^2z$. Integration using \eqref{mom} and \eqref{fatou} gives
\[
 \E D_X(b-h)\geq\alpha d-\frac{\alpha^2}{2}
 \big(1-2l+2.1s^2+e/4\big),
\]
as required.
\end{proof}

\begin{proposition}[Uniform estimate for the dipole]\label{uniform}
For all bounded responses $|f|,|g|\leq1$, $0\leq\alpha\leq0.04$ and $\beta=\alpha-\alpha^2/2$,
\begin{equation}\label{betaineq}
 \delta\geq\frac{2\beta}{3}\big(\tfrac34-c_1\big)-\frac{\alpha^2}{2}.
\end{equation}
\end{proposition}
\begin{proof}
For odd signs apply Lemma~\ref{linear} in both orders with $w=\kappa(m_f-m_g)$ on the first side and $-w$ on the second, where $\kappa=0.042$. Then $s^2=\kappa^2D_0$ and the average of the two values of $l$ is $\kappa D_0$. The first term on the right of \eqref{shiftlemma} is $\kappa D_0$ in either order. By \eqref{rough}, $e\leq4d$ and \eqref{firstcircle},
\[
 \delta\geq\beta\bar x-\frac{\alpha^2}{2}
 +\big(\kappa-\kappa^2-1.05\alpha^2\kappa^2\big)D_0 ,
\]
where we dropped $\alpha^2\kappa D_0\geq0$. The displayed coefficient of $D_0$ exceeds $0.0402$, whereas $\beta\leq0.0392$. Now use \eqref{two} and the reduction to odd signs. The resulting inequality is affine in the two pairings, so the reduction loses nothing.
\end{proof}

\begin{corollary}[Stability in $L^1$]\label{stability}
If $\delta\leq0.0008$, there is a common pole $p$ such that, with $a=\sqrt{2\delta}$,
\begin{equation}\label{sharpstab}
 \frac{\norm{f-h_p}_1^2+\norm{g-h_p}_1^2}{2}
 \leq\frac{4a}{1-a/2}.
\end{equation}
\end{corollary}
\begin{proof}
When $\delta=0$ use Corollary~\ref{cor:bilinear}. Otherwise set $\alpha=a\leq0.04$ in \eqref{betaineq}. It gives
\[
 0\leq\tfrac34-c_1\leq\frac{3a}{2(1-a/2)} .
\]
In particular $c_1>0$. Write $m=(m_f+m_g)/2$ and choose $p=m/|m|$, which is defined since $|m|^2\geq m_f\cdot m_g=c_1/3$. For any response $f$,
\[
 \tfrac12-p\cdot m_f=\int |p\cdot x|\,|f(x)-h_p(x)|\dd\sigma(x)
 \geq\tfrac14\norm{f-h_p}_1^2 .
\]
Indeed $|p\cdot X|$ is uniform on $[0,1]$. For fixed mass $b=\norm{f-h_p}_1$, a density bounded by two has smallest first moment when it fills $[0,b/2]$ at density two. Average this estimate for $f,g$ and use
\[
 \tfrac12-|m|\leq2(\tfrac14-|m|^2)\leq\tfrac23(\tfrac34-c_1).
\]
This proves \eqref{sharpstab}, and hence \eqref{stabilityintro}.
\end{proof}

\subsection{The leading upper estimate}
For every pair,
\begin{equation}\label{excess}
 \ip{f}{A_\eps g}-\lineH(\eps)=
 -(1+\eps)\delta+\eps(\tfrac34-c_1).
\end{equation}
For sufficiently small $\eps>0$ choose
\[
 \beta=\frac{3\eps}{2(1+\eps)},\qquad
 \alpha=1-\sqrt{1-2\beta}=\tfrac32\eps+O(\eps^2).
\]
The term containing $c_1$ cancels when we insert \eqref{betaineq} in \eqref{excess}. Consequently
\begin{equation}\label{upper}
 0\leq N(A_\eps)-\lineH(\eps)\leq\tfrac12(1+\eps)\alpha^2
 =\tfrac98\eps^2+O(\eps^3).
\end{equation}
The lower bound follows by testing on aligned hemispheres. The estimate is uniform over all measurable responses, including pairs depending on $\eps$. For example, taking $\alpha=0.037$ and $\eps=2\beta/(3-2\beta)$ already gives $N(A_\eps)<0.692438088$ by direct substitution. The point of varying the shift in the next estimate will be to reduce the cost in \eqref{rough}.

\section{Perturbing the equator}\label{sec:shape}
We now construct pairs that attain the leading term of \eqref{upper}. A generic displacement has a quadratic cost in the $W$ pairing. By choosing the two displacement profiles together one can cancel this cost. The fourth-order term then determines the size and shape of a profitable deformation.

Write $x=(\sqrt{1-z^2}\cos\phi,\sqrt{1-z^2}\sin\phi,z)$, so $\dd\sigma=\dd z\,\dd\phi/(4\pi)$. Angle averages use probability measure on the circle, denoted by $\av{\cdot}$. Let $a,b$ be fixed real smooth functions satisfying $a(\phi+\pi)=-a(\phi)$ and likewise for $b$. For small real $r$ put
\begin{equation}
 f_r(x)=\sgn(z-ra(\phi)),\qquad g_r(x)=\sgn(z-rb(\phi)).
\end{equation}
They are odd signs. Let $J$ be convolution on the circle with $\pv\sec\phi$ and $S$ convolution with $\fp\sec^2\phi$, the finite part defined by the distributional derivative of $\pv\tan\phi$. On the modes used below,
\begin{equation}\label{mult}
 J e^{im\phi}=(-1)^{(|m|-1)/2}e^{im\phi}\quad(m\text{ odd}),\qquad
 S e^{im\phi}=-|m|(-1)^{m/2}e^{im\phi}\quad(m\text{ even}).
\end{equation}
The first formula follows from \eqref{eq:J}. For the second use $\pv\tan\phi=\sin\phi\,\pv\sec\phi$, shift the Fourier indices and differentiate.

\begin{lemma}\label{expand}
For fixed $a,b$,
\begin{align}
 \ip{f_r}{Wg_r}
 &=\log2-\tfrac12 r^2\norm{a-Jb}_2^2+r^4Q(a,b)+O_{a,b}(r^6),\label{expansion}\\
 Q(a,b)&=-\tfrac1{12}\av{a^4+b^4}
 +\tfrac16\big(\circip{a^3}{Jb}+\circip{a}{Jb^3}\big)
 -\tfrac14\circip{a^2}{S b^2}.\label{Q}
\end{align}
\end{lemma}
\begin{proof}
Put $h=\sgn z$. The term involving $f_r-h$ and $Wh$ is
\[
 -\left\langle\int_0^{ra(\phi)}\atanh z\,\dd z\right\rangle
 =-\tfrac12r^2\av{a^2}-\tfrac1{12}r^4\av{a^4}+O(r^6),
\]
and similarly for $b$. For the mixed term apply the spherical cutoff first, then put $z=rsa(\phi)$, $w=rtb(\psi)$ in the two oriented integrals. This yields
\begin{equation}\label{cross}
 r^2\int_0^1\!\!\int_0^1\left\langle
 a(\phi)b(\psi)\,\pv\frac1{G_{r^2}}\right\rangle_{\phi,\psi}\dd s\,\dd t,
\end{equation}
where $c=\cos(\phi-\psi)$ and
\[
 G_\rho=\rho st\,a(\phi)b(\psi)+
 c\sqrt{1-\rho s^2a(\phi)^2}\sqrt{1-\rho t^2b(\psi)^2}.
\]
For clarity, the principal value in \eqref{cross} uses $|G_\rho|>\eta$ before $\eta\downarrow0$. Near the zero set of $c$, the derivative in $\phi$ of $G_\rho$ is bounded away from zero uniformly for $s,t\in[0,1]$ and small $|\rho|$. A smooth partition of unity and the local coordinate $u=G_\rho$ therefore reduce the singular integrals to $\pv\int \chi_\rho(u)\dd u/u$ with smooth compactly supported amplitudes and uniform derivative bounds. Subtracting the value at zero with an even cutoff justifies passage to the limit and differentiation twice in $\rho$. Away from the zero set ordinary Taylor expansion applies.

In these same coordinates the derivative of $\pv(1/u)$ is $-\fp(1/u^2)$. Indeed, for each fixed test density in a coordinate patch, the density $\chi_\rho$ in the new coordinate satisfies $\partial_\rho\chi_\rho=-\partial_u(V_\rho\chi_\rho)$, where $V_\rho$ is $\partial_\rho G_\rho$ expressed in that coordinate. This follows by differentiating against a smooth test function. Pairing with $\pv(1/u)$ gives the chain rule by integration by parts. At $\rho=0$ it gives
\[
 \left.\partial_\rho\pv\frac1{G_\rho}\right|_0
 =\tfrac12(s^2a^2+t^2b^2)\pv\frac1c-st\,a b\,\fp\frac1{c^2}.
\]
Here $c\,\fp(1/c^2)=\pv(1/c)$ and $\fp(1/c^2)=(\pv\tan)'$ in the angular difference, by the same chain rule. Integrating $s,t$ gives \eqref{Q}. The quadratic terms combine as claimed because $J$ is an isometry on odd modes.
\end{proof}

\subsection{A threefold deformation}
Take $a(\phi)=\cos(3\phi)$ and $b=-a$. Then $Jb=a$, $Ja=b$ and $a^2=(1+\cos6\phi)/2$. Hence $\av{a^4}=3/8$ and $\circip{a^2}{S b^2}=3/4$. Lemma~\ref{expand} gives
\begin{equation}\label{three}
 \ip{f_r}{Wg_r}=\log2-\frac{r^4}{8}+O(r^6).
\end{equation}
Threefold rotation symmetry kills the horizontal first moments. The vertical moment of each sign is exactly $1/2-r^2/4$, so
\begin{equation}
 \ip{f_r}{P_1g_r}=3(1/2-r^2/4)^2
 =\tfrac34-\tfrac34r^2+\tfrac3{16}r^4 .
\end{equation}
It follows that
\begin{equation}\label{gain}
 \ip{f_r}{A_\eps g_r}-\lineH(\eps)
 =\tfrac34\eps r^2-\left(\frac{1+\eps}{8}+\frac{3\eps}{16}\right)r^4
 +O((1+\eps)r^6).
\end{equation}
For each fixed $\eps>0$, the positive quadratic term wins for all sufficiently small nonzero $r$. For $\eps\downarrow0$, substitute $r^2=3\eps$ to obtain
\begin{equation}
 N(A_\eps)-\lineH(\eps)\ge\tfrac98\eps^2-C\eps^3 .
\end{equation}
Together with \eqref{upper} this proves the quadratic term in \eqref{sharp} and the strict inequality for every $\eps>0$.

The same example proves sharpness of the exponent in \eqref{stabilityintro}. By \eqref{three}, $\delta=r^4/8+O(r^6)$. For every pole $p$, integration of the strip between the two graphs gives
\[
 \norm{f_r-h_p}_1+\norm{g_r-h_p}_1
 \geq\norm{f_r-g_r}_1=2|r|\av{|\cos(3\phi)|}=\frac{4|r|}{\pi}.
\]
Thus the order $\delta^{1/4}$ persists even after optimizing the common pole.

\subsection{Why the third mode is selected}
The vanishing of the quadratic loss in \eqref{expansion} only requires $b=Ja$. Thus infinitely many modes compete at fourth order. We can compare them all for fixed smooth profiles.

\begin{proposition}\label{proptails}
Write $a=\operatorname{Re}p$ where
\[
 p(\phi)=\sum_{j\ge0} c_j e^{i(2j+1)\phi},\qquad
 p_k(\phi)=\sum_{j\ge k} c_j e^{i(2j+1)\phi},
 \qquad b=Ja .
\]
Then
\begin{align}
 Q(a,Ja)&=-\tfrac18\sum_{k\ge1}\av{|p_k|^4},\label{tails}\\
 \tfrac34-\ip{f_r}{P_1g_r}&=\tfrac34 r^2\sum_{j\ge1}|c_j|^2+O_a(r^4).\label{first}
\end{align}
\end{proposition}

\begin{proof}
Set $u=\operatorname{Re}p$, $v=\operatorname{Im}p$ and let $\Lambda$ be the circle multiplier $|m|$. By \eqref{mult}, $b(\phi+\pi/2)=-v(\phi)$, so $S b^2=-\Lambda(v^2)$. Since $Jb=a$ and $Ja=b$, equation \eqref{Q} becomes
\[
 Q=\tfrac1{12}\av{u^4+v^4}+\tfrac14\circip{u^2}{\Lambda v^2}.
\]
The mean of $p^4$ is zero because $p$ has strictly positive frequencies. Thus $\av{u^4+v^4}=\tfrac34\av{|p|^4}$. Using $u^2+v^2=|p|^2$, $u^2-v^2=\operatorname{Re}(p^2)$ and the complex $L^2$ pairing for the last term gives
\begin{equation}
 16Q=\av{|p|^4}+\circip{|p|^2}{\Lambda |p|^2}
 -\tfrac12\circip{p^2}{\Lambda p^2}.
\end{equation}
On expanding into monomials $c_i c_j\overline{c_k c_l}$ with $i+j=k+l$, the coefficient is
$1+2|i-k|-(i+j+1)$. Symmetrizing in $k,l$ replaces it by
\[
 |i-k|+|i-l|-(i+j)=-2\min(i,j,k,l).
\]
Counting how many positive integers are at most this minimum gives \eqref{tails}. All expansions are absolutely summable for smooth profiles.

The vertical first moment of $f_r$ equals $1/2-r^2\av{a^2}/2$. Identifying the horizontal plane with $\mathbb C$, its horizontal moment equals
$-r\av{e^{i\phi}a(\phi)}+O_a(r^3)=-r\overline{c_0}/2+O_a(r^3)$. The same leading horizontal term occurs for $g_r$, and $\av{a^2}=\av{b^2}=\tfrac12\sum_j|c_j|^2$. Substitution into $3m_{f_r}\cdot m_{g_r}$ proves \eqref{first}.
\end{proof}

Let $M=\sum_{j\ge1}|c_j|^2$ and $B=\sum_{k\ge1}\av{|p_k|^4}$. Then $B\ge\av{|p_1|^4}\ge M^2$. For $r^2=s\eps$ with $s\ge0$ fixed, the coefficient of $\eps^2$ in the excess for this family is
\begin{equation}
 \tfrac34 s M-\tfrac18 s^2 B\le\tfrac98 .
\end{equation}
If $M>0$, the largest coefficient equals $9/8$ precisely when $c_j=0$ for all $j\ge2$ and $sM=3$. The first mode is a common infinitesimal rotation. The remaining mode is exactly the third.

This classification concerns fixed smooth profiles at the indicated scaling. The upper bound \eqref{upper} applies without a profile assumption. Neither argument identifies all maximizers at a fixed positive $\eps$.

\subsection{The ninth frequency in slope coordinates}\label{sec:ninth}
The preceding calculation selects the first nontrivial mode. To determine the next coefficient, we allow the profile itself to depend on the amplitude. We use the slope
$u=x_3/\sqrt{1-x_3^2}$, so that the scalar product of two directions of slopes $u,v$ and longitude difference $\theta$ is
$(\cos\theta+uv)/\sqrt{(1+u^2)(1+v^2)}$. The numerator is particularly convenient for expanding the singular integral.

Write $U=\cos(3\phi)$, $V=\cos(9\phi)$ and fix $c\in\R$. The identity $4U^3=3U+V$ suggests testing the pair
\begin{equation}\label{profiles}
 h=aU+ca^3V,\qquad f=\sgn(u-h),\qquad g=\sgn(u+h),\qquad s=a^2.
\end{equation}
Here $a$ is a scalar amplitude. Define $X_*=\bar x+D_0$ as in \eqref{two}. The two moments are axial by the threefold symmetry and their vertical components coincide. Integrating the height against $\dd u/(2(1+u^2)^{3/2})$ gives
\begin{equation}\label{slopeMoment}
 (m_f)_3=(m_g)_3=\tfrac12\av{(1+h^2)^{-1}},\qquad
 X_*=\tfrac12\big(1-\av{(1+h^2)^{-1}}^2\big)
 =\tfrac s2-\tfrac{s^2}2+O_c(s^3).
\end{equation}
Indeed $\av{UV}=0$, $\av{U^2}=1/2$ and $\av{U^4}=3/8$.

\begin{lemma}\label{sixth}
For the signs in \eqref{profiles},
\begin{equation}\label{waveexp}
 \ip{Wf}{g}=L-\frac{s^2}{8}
 +\left(\frac18-\frac c2-c^2\right)s^3+O_c(s^4).
\end{equation}
\end{lemma}
\begin{proof}
Subtract the common hemisphere from each sign. In the notation of Appendix~\ref{app:cert} the result is $L-2J_h(1)+C(1)$, with $k=-h$. For small complex $a$ the two waves on the displaced contour are uniformly $O_c(|a|)$. Thus the contour argument there applies and the expansion is analytic and even in $a$ (using the real Taylor coefficients). The single-strip integral gives
\[
 J_h(1)=\tfrac12\av{h^2}-\tfrac5{12}\av{h^4}
                 +\tfrac{11}{30}\av{h^6}+O_c(s^4).
\]
To spell out the mixed integral, let $M$ be the odd-frequency multiplier
$c_1^*(|i|)+c_3^*(|i|)$ from Appendix~\ref{app:cert}. Grouping \eqref{crosscoef} by total degrees two, four and six gives
\begin{align*}
 C(1)={}&-\circip{h}{Jh}+\tfrac23\circip{h}{J(h^3)}
                -\tfrac14\circip{h^2}{S(h^2)}\\
 &+s^3\left(-\tfrac25\circip{U}{J(U^5)}
              +\tfrac14\circip{U^2}{S(U^4)}
              -\tfrac19\circip{U^3}{M(U^3)}\right)+O_c(s^4).
\end{align*}
The three inner products in parentheses are $-5/16,3/4,-3/8$, respectively. For the last one, the multipliers at $3,9$ are $3,-39$. In the first line, $JU=-U$, $JV=V$, $\av{U^3V}=1/8$ and $\circip{U^2}{S(UV)}=3/4$. Consequently
\begin{align*}
 -2J_h(1)&=-\tfrac s2+\tfrac5{16}s^2+
       \left(-\tfrac{11}{48}+\tfrac{5c}{12}-\tfrac{c^2}{2}\right)s^3+O_c(s^4),\\
 C(1)&=\tfrac s2-\tfrac7{16}s^2+
       \left(\tfrac{17}{48}-\tfrac{11c}{12}-\tfrac{c^2}{2}\right)s^3+O_c(s^4).
\end{align*}
Adding proves \eqref{waveexp}.
\end{proof}

The cubic coefficient in \eqref{waveexp} equals $3/16-(c+1/4)^2$. Take $c=-1/4$, $\beta=3\eps/(2(1+\eps))$ and $s=2\beta$. By \eqref{two}, \eqref{excess} and \eqref{slopeMoment},
\begin{equation}\label{attain}
 \frac{\ip{f}{A_\eps g}-\lineH(\eps)}{1+\eps}
 =\beta X_*-\delta
 =\frac{\beta^2}{2}-\frac{\beta^3}{2}+O(\beta^4).
\end{equation}
The matching upper bound will hold for arbitrary measurable responses. In particular, finding the optimal coefficient within \eqref{profiles} suffices for the construction without any assumption that all maximizing pairs have this form.

\section{Direction-dependent shifts and the cubic term}\label{sec:tilt}
The estimate \eqref{rough} bounds the cost of a shift by its squared length. It loses precision when $w$ points along a nearly maximal first moment. For example if $f=h_p$, then $T=p\cdot X$ almost surely. Indeed $\E[X\mid T]=pT$ and $\E(p\cdot X)^2=\E T^2$ imply this equality. A shift $h=\lambda p\cdot X$ with $0\leq\lambda<1$ never crosses the zero of $H$. Its cost is exactly zero. This observation suggests estimating the cost in terms of the part of the shift that is unpredictable from $T$.

We first give the shift estimates needed for \eqref{sharp}. We will also use them at a fixed parameter to prove the following bound.
\begin{proposition}\label{tilt}
For $\beta=0.04$, $K=0.00077768$ and all real $|f|,|g|\leq1$,
\begin{equation}\label{tiltineq}
 \delta\geq\frac{2\beta}{3}\big(\tfrac34-c_1\big)-K .
\end{equation}
\end{proposition}
All terminating decimals used in the proof denote rational numbers.

\subsection{The cost of moving the zero}
Keep $h=w\cdot X$, $s=|w|$, $l=2m_f\cdot w$ and set $V=s^2-l^2$. By Theorem~\ref{coupling} the conditional moments $M_j(t)=\E[h^j\mid T=t]$ are polynomials of degree at most $j$. Simultaneous negation of $X,T$ gives their parity $j$.

\begin{lemma}\label{cost}
If $s\leq0.042$, then
\begin{align}
 R(w)&\leq \E\big[|T-h|-|T|+h\sgn T\big]\notag\\
 &=\sum_{j=2}^\infty\frac{[t^{j-2}]M_j(t)}{j(j-1)}
 \leq \left(\tfrac14+\tfrac{11}{18}s\right)V+2s^4 .\label{series}
\end{align}
Here $[t^m]$ extracts the coefficient of $t^m$. In particular $R(w)\leq0.276V+2s^4$.
\end{lemma}
\begin{proof}
The first inequality follows as in \eqref{rough} because $|z-h|-|z|+h\sgn z=2(h\sgn z-|z|)_+$ for $z\ne0$. Suppose first that the conditional law of $X$ given $T=t$ has density $p(x,t)$ relative to $\sigma$, polynomial in $t$ of uniformly bounded degree. For fixed $x$ the integral against $p(x,t)\dd t/2$ is the oriented integral
\[
 \int_0^{w\cdot x}(w\cdot x-t)p(x,t)\dd t .
\]
Integrating the monomial $t^{j-2}$ gives $(w\cdot x)^j/(j(j-1))$ for either sign of the upper endpoint. Integration in $x$ gives the sum in \eqref{series}, finite in this case.

For a general coupling, draw $X_N$ conditionally on $X$, independently of $T$ given $X$, with density $(N+1)((1+X\cdot x)/2)^N$ at $x$ relative to $\sigma$. This normalized approximate identity gives $X_N\to X$ in probability. Its density given $T=t$ is a polynomial in $t$ by \eqref{poly}. The smoothed moments $M_{j,N}$ still have degree at most $j$, because zonal convolution acts diagonally on spherical harmonics. For fixed $j$ they converge uniformly to $M_j$ by uniform approximation of the continuous input followed by conditional contraction. Thus the coefficients converge. The cost on the left converges by the Lipschitz bound in the shift.

For the original and smoothed moments alike the supremum norm is at most $s^j$. For $j\geq4$ each Chebyshev coefficient is bounded by $2s^j$ by cosine orthogonality. Only the Chebyshev polynomials of degrees $j$ and $j-2$ can contribute to $[t^{j-2}]M_j$, and their corresponding coefficients have magnitudes $j2^{j-3}$ and $2^{j-3}$ by the Chebyshev recurrence. The absolute tail is therefore bounded by
\begin{equation}\label{cheb}
 \sum_{j\geq4}\frac{(j+1)2^{j-2}s^j}{j(j-1)}
 \leq\frac{20s^4}{12(1-2s)}\leq2s^4 .
\end{equation}
This justifies taking the limit in the sum.

For the leading terms let $Y=h-lT$. By \eqref{regress} we have $\E[Y\mid T]=0$. The second conditional moment is an even quadratic with mean $V/3$, since $X$ is uniform. Thus
\[
 \E[Y^2\mid T=t]=A(1-t^2)+Bt^2,\qquad A,B\geq0,\quad 2A+B=V .
\]
The quadratic contribution to \eqref{series} is $A/2\leq V/4$. The odd cubic $J(t)=\E[Y^3\mid T=t]$ satisfies
\[
 |J(1/2)|\leq(3s/2)(3V/8),\qquad |J(1)|\leq2sV .
\]
Indeed $|Y|\leq s(1+|t|)$ and the polynomial estimates extend to the endpoints by continuity. Consequently $|[t]J|=|8J(1/2)-J(1)|/3\leq13sV/6$. Expanding $(Y+lT)^3$ adds at most $3sA$ to the linear coefficient. After division by six the cubic contribution is at most $11sV/18$. Together with $1/4+11(0.042)/18<0.276$ and \eqref{cheb} this proves the bound.
\end{proof}

\subsection{Using the second circle frequency}
Appendices~\ref{app:circle} and~\ref{app:long} give, for an odd sign,
\begin{equation}\label{piece}
 d\geq x_f,\qquad e\leq E(x_f)+16(d-x_f),\qquad
 E(x)=\begin{cases}5x^2&0\leq x\leq0.075,\\4x&0.075<x\leq1/2.\end{cases}
\end{equation}
For the first interval use $x_f=2D(1-D)$, $D=1/2-|m_f|$, and $2(1/24)(23/24)>0.075$ in Lemma~\ref{cubic}. For the second use $e\leq4d$. The improvement from a linear to a quadratic bound on $e$ near the hemisphere is useful here. In \eqref{shiftlemma} we may replace $d,e$ by $x_f,E(x_f)$ whenever $0\leq\alpha\leq0.052$, since the discarded term has coefficient $\alpha-2\alpha^2\geq0$.

\subsection{The uniform upper bound through third order}\label{sec:cubicupper}
We now prove the other half of \eqref{sharp}. Put $\beta=3\eps/(2(1+\eps))$ and let $\beta\downarrow0$. By \eqref{excess} it suffices to bound $\beta X_*-\delta$ for odd signs, where $X_*=\bar x+D_0$. Apply Lemma~\ref{linear} in both orders. In each order set $u=2m_f$, $x=x_f$, $r=|u|^2=1-2x$ and choose $w=\beta u$. This gives
\[
 l=\beta r,\qquad s^2=\beta^2r,\qquad V=2\beta^2xr.
\]
The mean of the two linear terms $(m_f-m_g)\cdot w$ is exactly $\beta D_0$. For each of the two remaining contributions, after subtracting $\beta x$, \eqref{series} and \eqref{piece} give the lower bound
\begin{equation}\label{smallshift}
\begin{aligned}
 G_\beta(x)={}&(\alpha-\beta)x
 -\tfrac12\alpha^2\big(1-2\beta r+2.1\beta^2r+E(x)/4\big)\\
 &-\left(\tfrac14+\tfrac{11}{18}\beta\right)2\beta^2xr-2\beta^4,
 \qquad \alpha=\min\{x,0.04\}.
\end{aligned}
\end{equation}
We have used $s\leq\beta$ in the cost estimate. Keeping $1/4$ in that estimate determines the coefficient of $\beta^2x$.

For $x\geq0.04$, $E(x)\leq4x$ and
$G_0(x)\geq0.04x-0.0008(1+x)>0$ uniformly. The difference $G_\beta-G_0$ tends to zero uniformly there. For $x\leq0.04$ one has $\alpha=x$ and $E(x)=5x^2$. Thus for all sufficiently small $\beta>0$,
\[
 G_\beta(x)\geq 0.49x^2-(\beta+\beta^2)x-2\beta^4.
\]
This is positive for $4\beta\leq x\leq0.04$. It remains to consider $0\leq x\leq4\beta$. On this interval $r=1+O(\beta)$, so \eqref{smallshift} gives the uniform estimate
\begin{align*}
 G_\beta(x)
 &=\tfrac12(1+2\beta)x^2-(\beta+\tfrac12\beta^2)x+O(\beta^4)\\
 &\geq-\frac{(\beta+\beta^2/2)^2}{2(1+2\beta)}-O(\beta^4)
 =-\tfrac12\beta^2+\tfrac12\beta^3-O(\beta^4).
\end{align*}
Averaging yields $\delta-\beta X_*\geq-\beta^2/2+\beta^3/2-O(\beta^4)$. By \eqref{two} this inequality is affine in the two pairings, so it passes to bounded responses by the reduction in Section~\ref{sec:def}. Combining with \eqref{attain} gives
\begin{equation}\label{cubicfinal}
 N(A_\eps)-\lineH(\eps)
 =(1+\eps)\left(\tfrac12\beta^2-\tfrac12\beta^3+O(\beta^4)\right)
 =\tfrac98\eps^2-\tfrac{45}{16}\eps^3+O(\eps^4).
\end{equation}
This completes the proof of Theorem~\ref{main}.

\subsection{A finite perturbation using both orientations}
Write $f_1=f,f_2=g$, $u_i=2m_{f_i}$, $r_i=|u_i|^2$, $x_i=(1-r_i)/2$ in this subsection. A bar denotes the arithmetic mean over $i=1,2$, with $j$ denoting the other index. Thus $D_0=|u_1-u_2|^2/4$. Use the shifts and parameters
\begin{align}
 \lambda&=0.030,\quad k=0.006,\quad S=\lambda+2k=0.042,\quad C=0.276,\notag\\
 w_i&=\lambda u_i+k(u_i-u_j),\qquad
 \alpha_i=\min\{0.052,0.031+x_i/4\}.\label{choices}
\end{align}
The first part of $w_i$ exploits the small cost along $u_i$. The second controls $D_0$. Set $l_i=w_i\cdot u_i$, $s_i=|w_i|\leq S$, $J=4k(\lambda+k)$ and $A=0.052$. Direct expansion gives
\[
 l_i=\lambda r_i+k((r_i-r_j)/2+2D_0),\qquad
 s_i^2=\lambda^2r_i+\lambda k(r_i-r_j)+JD_0.
\]
The average of $(m_{f_i}-m_{f_j})\cdot w_i$ is $SD_0$. We use
\begin{align}
 \overline{s_i^2-l_i^2}&\leq\lambda^2\overline{r_i(1-r_i)}+JD_0,\label{comb1}\\
 \overline{\alpha_i^2 l_i}&\geq\lambda\overline{\alpha_i^2r_i}-2k(0.026)D_0,\label{comb2}\\
 \overline{\alpha_i^2s_i^2}&\leq\lambda^2\overline{\alpha_i^2r_i}+JA^2D_0,\label{comb3}\\
 \overline{s_i^4}&\leq\lambda^4+24(\lambda^3k+S^2k^2)D_0 .\label{comb4}
\end{align}
For \eqref{comb1}, $\overline{l_i^2}\geq\lambda^2\overline{r_i^2}$ since the cross term has nonnegative mean by $\overline{r_i(r_i-r_j)}=(r_1-r_2)^2/2$. In \eqref{comb2} the function $\alpha^2$ is $0.026$-Lipschitz in $x$ and $(r_1-r_2)^2\leq16D_0$. Hence $k(\alpha_1^2-\alpha_2^2)(r_1-r_2)/4\geq-2k(0.026)D_0$. The mixed term in \eqref{comb3} is nonpositive by monotonicity. For \eqref{comb4} expand $|z|^4$ at $\lambda u_i$ with increment $k(u_i-u_j)$. The Hessian norm is at most $12S^2$ along the segment. The mean linear term is
\[
 4\lambda^3k\big((r_1-r_2)^2/4+2D_0\bar r\big)\leq24\lambda^3k D_0.
\]
The Taylor remainder is at most $24S^2 k^2D_0$.

Apply Lemma~\ref{linear} in both orders with \eqref{series} and \eqref{piece}. By self-adjointness the left side stays fixed. Averaging and using \eqref{comb1}--\eqref{comb4} gives
\begin{align}
 \delta&\geq\overline{F(x_i)}+B D_0,\label{orientation}\\
 B&=S-CJ-2k(0.026)-1.05JA^2-48(\lambda^3k+S^2k^2)>0.0414,\notag\\
 F(x)&=\alpha x-\tfrac12\alpha^2\big(1-2\lambda r+2.1\lambda^2r+E(x)/4\big)
 -C\lambda^2 r(1-r)-2\lambda^4,\notag
\end{align}
where $r=1-2x$ and $\alpha=\min\{A,0.031+x/4\}$.

\begin{proof}[Completion of the proof of Proposition~\ref{tilt}]
Put $R_0(x)=F(x)-\beta x+K$. We check positivity directly. On $[0,0.075]$ write $y=x-0.038445$ and $R_0=\sum_{j=0}^4a_jy^j$. Substitution gives
\[
 a_0>3\cdot10^{-9},\quad |a_1|<10^{-6},\quad a_2>0.217,\quad
 |a_3|<0.020,\quad |a_4|<0.040.
\]
Since $|y|<0.04$, this implies $R_0>3\cdot10^{-9}-10^{-6}|y|+0.216y^2>0$ by completing a square. For $0.075<x\leq0.084$ the polynomial is cubic. With $z=x-0.075$,
\[
 R_0>0.0002+0.014z+0.204z^2-0.035z^3>0 .
\]
For $0.084\leq x\leq1/2$ the quadratic satisfies $R_0>0.00034+0.010(x-0.084)>0$. These coefficient checks use only rational substitution. Since $B>\beta$, equations \eqref{orientation} and \eqref{two} prove \eqref{tiltineq} for odd signs, hence for all bounded responses.
\end{proof}

Take $\eps=2\beta/(3-2\beta)=2/73$ in \eqref{excess}. Since $\log2<0.6931471805599454$ by summing the first thirty terms of the exponential series at this argument, we obtain
\begin{equation}\label{finite}
 N(A_\eps)\leq\frac{(3/2)(L+K)-(3/4)\beta}{3/2-\beta}
 <\frac{10108872908399181}{14600000000000000}<0.692388556.
\end{equation}
This proves the upper bound of \eqref{interval}. Lemma~\ref{lem:matrix} gives \eqref{num} using $\crit=1/\KG$. The argument up to \eqref{finite} is independent of the sign pairs used below.

\section{A lower bound valid for the entire affine family}\label{sec:floor}
For a fixed pair of signs the score is a line in $\eps$. A high intercept and a nonnegative slope give a lower bound on the positive half-line. The calculation in Section~\ref{sec:ninth} suggests using a third and a ninth frequency to adjust the slope while retaining a high intercept.

Return to the slope coordinate $u=x_3/\sqrt{1-x_3^2}$. Then
\[
 x=\frac{(\cos\phi,\sin\phi,u)}{\sqrt{1+u^2}},\qquad
 \dd\sigma=\frac{\dd\phi}{2\pi}\frac{\dd u}{2(1+u^2)^{3/2}} .
\]
Define the sign pair by the exact formulas
\begin{equation}\label{waves}
 \begin{aligned}
 h(\phi)&=0.288207\cos(3\phi)-0.0057\cos(9\phi),\qquad k=-h,\\
 f(x)&=\sgn(u-h(\phi)),\qquad g(x)=\sgn(u-k(\phi)).
 \end{aligned}
\end{equation}
The ratio $-0.0057/(0.288207)^3$ is approximately $-0.2381$, close to the asymptotic coefficient $-1/4$ in \eqref{profiles} at the maximizing choice of $c$. Only the exact numbers in \eqref{waves} enter the certificate. Both signs are odd and have threefold rotation symmetry, so their horizontal moments vanish. As in \eqref{slopeMoment}, integrating along each meridian gives
\begin{equation}\label{dipcalc}
 (m_f)_3=(m_g)_3=\tfrac12\E_\phi(1+h^2)^{-1},\qquad
 c_1=\tfrac34\big(\E_\phi(1+h^2)^{-1}\big)^2 .
\end{equation}
For $B=\ip{Wf}{g}$ we have the enclosures
\begin{equation}\label{pairbox}
 \begin{aligned}
 0.69237741109260 &< B   <0.69237741109262,\\
 0.69237731597045 &< c_1 <0.69237731597048 .
 \end{aligned}
\end{equation}
The small difference between the two numbers makes control of the singular integral important. Appendix~\ref{app:cert} gives the expansion, a uniform estimate on its remainder and the finite calculation.

We shall also use the simpler pair obtained by replacing $h$ by $h_0(\phi)=0.3\cos(3\phi)$ and setting $k_0=-h_0$. Write $B_0,c_{1,0}$ for the corresponding scores. Then
\begin{equation}\label{singlebox}
 0.69222170945<B_0<0.69222170946,\qquad c_{1,0}=\frac{75}{109}.
\end{equation}
The first estimate uses the same expansion. For the second, the mean of $(1+a^2\cos^2(3\phi))^{-1}$ is $(1+a^2)^{-1/2}$ by tangent substitution on a quadrant. This pair has a smaller intercept but a larger slope.

\begin{proof}[Completion of the proof of Theorem~\ref{range}]
For $\eps\leq0.013$ the hemisphere line gives
\[
 N(A_\eps)\geq\lineH(\eps)\geq\lineH(0.013)>0.692388556 .
\]
Here $L>0.6931471805599453$ follows from the positive series for $2\atanh(1/3)$. At the other end, for $\eps\geq0.05$, \eqref{singlebox} gives
\[
 N(A_\eps)\geq B_0+\eps(B_0-c_{1,0})\geq 1.05B_0-0.05c_{1,0}>0.692388556 .
\]
The norm is continuous by the triangle inequality. In view of \eqref{finite} it attains a minimum, and every minimizing parameter lies in $(0.013,0.05)$. For such $\eps$, equation \eqref{pairbox} yields
\[
 N(A_\eps)\geq B+\eps(B-c_1)>1.013B-0.013c_1>0.692377412 .
\]
The vector assertion follows from Theorem~\ref{main} and Lemma~\ref{lem:matrix}.
\end{proof}

Thus the minimum lies in an interval of length $0.000011144$. Even an exact minimization would leave a gap to the score of \cite{Pokutta} for the coordinate assignment. The argument concerns $N(A_\eps)$ over the whole line. It makes no claim about ratios using a different vector assignment outside the range where the vector optimum is known to equal one.

\section{Werner states and further questions}
For the two-qubit Werner state
\[
 \rho_v=v\lvert\psi^-\rangle\langle\psi^-\rvert+(1-v)I_4/4,\qquad 0\leq v\leq1,
\]
projective spin measurements along $x,y\in\Sph$ give correlation $-v\,x\cdot y$ and zero marginals.
The maximal Bell score for a correlation matrix $M$ is $vQ_3(M)$, with local bound $C(M)$.
Conversely, a local model for these correlations can reproduce the zero marginals by multiplying both outputs by the same independent fair sign.
Thus the threshold for projective measurements is $v_{\mathrm{crit}}=1/\KG$ \cite{AcinGisinToner}.
Indeed, for each finite set of settings, separation from the convex hull of deterministic correlation matrices proves that the matrix inequalities suffice for locality. Compactness of the space of probability laws on pairs of sign assignments then gives a common model for all settings.

Theorem~\ref{range} gives $\crit<0.692388556$. The passage to finite settings can also be made at a specified precision. For instance, with $\eta=10^{-3}$ and the value of $\eps$ in \eqref{finite}, the partition in Lemma~\ref{lem:matrix} gives
\[
 \frac{Q_3(M)}{C(M)}\geq \frac{1-2\eta^2}{N(A_\eps)}
 >\frac{1-2\cdot10^{-6}}{0.692388556}>1.44427 .
\]
The stronger bounds reported in \cite{Pokutta} give $1/1.445215237167<\crit<0.692355902752$. These conclusions concern projective measurements.

\subsection{Further questions}
Theorem~\ref{main} settles the question of when the hemisphere line ceases to be optimal and determines the first two nonzero terms of the excess. A further question is whether, after a common rotation, maximizing pairs for small positive $\eps$ have boundaries that can be described by smooth threefold profiles. Proposition~\ref{proptails} explains the preference for this symmetry at leading order. Proving regularity and excluding other profiles at finite $\eps$ would require additional information on near equality in the conditional estimates.

There is also a question about the choice of operator. The pair in \eqref{waves} places a restriction on every multiple of $W-P_1$ added to $W$. Can one use the conditional polynomial identities to control several spherical projections simultaneously and obtain a smaller sign norm while fixing the coordinates?

\subsection*{Reproducibility}
The supplement \texttt{verify\_v3.py} uses exact integer and rational arithmetic in the Python standard library. It checks the Fourier coefficients in Lemma~\ref{sixth}, the conversion in \eqref{cubicfinal}, the scalar comparisons in Sections~\ref{sec:def} and~\ref{sec:tilt}, and the enclosures in Section~\ref{sec:floor} using Appendix~\ref{app:cert}. Run \texttt{python verify\_v3.py} with Python 3.9 or later and assertions enabled. The analytic estimates, error bounds and recursions are given in the text.
The SHA-256 digest of the script with LF line endings begins with \texttt{dfb89cba23be223c}.
\ifx\VerificationURL\empty\else
The script and expected output are available in
\href{\VerificationURL}{\texttt{github.com/gurvir15/hemisphere-rigidity}, commit \texttt{cd88511}}.
\fi

\appendix

\section{Two circle frequencies}\label{app:circle}
We prove the inequalities connecting the conditional moments \eqref{dk} to the spherical energies $r_j(f)=\|P_j f\|_2^2$. At frequency one the error is positive. At frequency two the error may change sign, but its negative part is controlled by the first error. Throughout this appendix $f$ is an odd sign and $a$ has the normalization \eqref{eq:ab}.

Fix $x$ and write $p(t)=a'(t)$ around the perpendicular circle. Choose an origin with $a(0)=a(\pi)=0$. Let
\[
 I_{k,x}=\int_0^\pi \sin(2ks)\E_t[p(t)p(t+s)]\dd s,
 \qquad u(t)=t+a(t),\quad v(t)=t-a(t).
\]
The expectation uses uniform longitude on the full circle. In this appendix $X$ denotes a monotone coordinate function. The sign $p$ equals a shifted restriction of $f$ by \eqref{eq:derivative}. The path $(u,v)$ is nondecreasing in each coordinate from $(0,0)$ to $(\pi,\pi)$. Write $v=V(u)$ and $u=X(v)$ almost everywhere in the respective coordinates. For nondecreasing $H$ with values in $[0,\pi]$, define
\begin{align}
 B(A,B')&=\cos A-\cos B'+\cos(B'-A)-1,\\
 R_k(H)&= k\int_{0<s<t<\pi}\sin(k(t-s))B(kH(s),kH(t))\dd s\dd t .
\end{align}
\begin{lemma}\label{circle}
For every integer $k\geq1$, with $\tau=(-1)^{k+1}$,
\begin{equation}
 \pi\left(\tau d_{k,x}+\frac{kI_{k,x}-1}{2}\right)=R_k(X)+R_k(V).
 \label{identity}
\end{equation}
In particular $R_1\geq0$ and $R_2(H)\geq-16 R_1(H^{-1})$ for either coordinate description.
\end{lemma}
\begin{proof}
First suppose that $p$ is a step sign with balanced positive and negative lengths on $[0,\pi]$. Since $\dd u=(1+p)\dd t$ and $a$ returns to zero, $\pi d_{k,x}=\int_0^\pi\cos(k(u-V(u)))\dd u$. By antipodal oddness,
\[
 \pi I_{k,x}=\int_{[0,\pi]^2}p(s)p(t)\sin(2k|t-s|)\dd s\dd t.
\]
Insert $p\dd t=\dd u-\dd t$ and use $\int_0^\pi\sin(2k|t-s|)\dd s=(1-\cos(2kt))/k$. The left side of (\ref{identity}) becomes $P+J+H_0$, where $l=u-w$, $h=V(u)-V(w)$, and
\begin{align*}
 P&=\int_0^\pi\{\cos(k(u+V(u)))+\tau\cos(k(u-V(u)))\}\dd u,\\
 J&=k\int_{w<u}\sin(kl)(\cos(kh)-1)\dd w\dd u,\\
 H_0&=k\int_{w<u}\cos(kl)\sin(kh)\dd w\dd u.
\end{align*}
Here $k\int_{w<u}\sin(kl)\dd w\dd u=\pi$. Direct integration of the two single-coordinate terms in $R_k(V)$ gives
\[
 J=R_k(V)-(1+\tau)\int_0^\pi\cos(ku)\cos(kV(u))\dd u.
\]
For $H_0$ insert
$\sin(kh)=kh-k^2\int_{V(w)<s<t<V(u)}\sin(k(t-s))\dd s\dd t$.
On the rectangle $0<w<X(s)$, $X(t)<u<\pi$, the integral of $k^2\cos(kl)$ equals
\[
 -B(kX(s),kX(t))+(\tau-1)(1-\cos(kX(s))).
\]
The linear term $kh$ uses the same rectangle with $s=t$ integrated over $s$. Interchanging the other integrals and using $k\int_s^\pi\sin(k(t-s))\dd t=1+\tau\cos(ks)$ gives
\[
 H_0=R_k(X)-(1-\tau)\int_0^\pi(1-\cos(kX(s)))\cos(ks)\dd s .
\]
If $k$ is odd the correction in $J$ cancels $P$. If $k$ is even, write $\sin(kV(u))=\int_0^{V(u)}k\cos(ks)\dd s$ in $P=-2\int\sin(ku)\sin(kV(u))\dd u$. This cancels the correction in $H_0$.

For measurable signs, with the origin chosen as above, approximate the positive set in measure by finite unions of intervals of the same length. Primitives converge uniformly. The monotone descriptions converge at continuity points by squeezing between neighboring levels of the limiting coordinate. Bounded convergence proves (\ref{identity}). Finally
\[
 B(A,B')=4\sin(A/2)\cos(B'/2)\sin((B'-A)/2).
\]
All factors are nonnegative at frequency one for $0\leq A\leq B'\leq\pi$.

For $k=2$ the integrated difference of the first two cosines in $B$ vanishes, as shown by the formula for $J$. To estimate the remaining term we must interchange the two monotone coordinates. Put $Z=H^{-1}$ in the monotone sense. Expand $1-\cos(2h)=4\int_{H(w)<s<t<H(u)}\cos(2(t-s))\dd s\dd t$, where $h=H(u)-H(w)$. On $0<w<A$, $B'<u<\pi$ the integral of $\sin(2(u-w))$ is $-\sin A\sin B'\sin(B'-A)$. Therefore
\begin{equation}
 R_2(H)=8\int_{s<t}\cos(2(t-s))\sin Z(s)\sin Z(t)\sin(Z(t)-Z(s))\dd s\dd t .
\end{equation}
Now $\cos(2l)\geq-\sin l$ on $[0,\pi]$, and the product of three sines is between zero and $2B(Z(s),Z(t))$ by the double-angle formula. This proves the one-sided bound.
\end{proof}

\subsection{Passage to the sphere}
Write
\[
 x_f=\tfrac12-\tfrac23 r_1(f),\qquad 0\leq x_f\leq \tfrac12.
\]
Here $|m_f|\leq1/2$ follows by testing along its direction. In the spherical average of $I_{k,x}$ the angular autocorrelation at separation $s$ is $\sum_\ell r_\ell(f)L_\ell(\cos s)$ by the addition formula, with $L_\ell$ the Legendre polynomial. The change of variable $t=\cos s$ gives the weights $2t$ and $8t^3-4t$ at $k=1,2$. Hence
\[
 \E I_{1,x}=\tfrac43r_1,\qquad \E I_{2,x}=\tfrac8{15}r_1+\tfrac{32}{35}r_3 .
\]
The sum of the first remainders divided by $\pi$ has mean $d-x_f$. Since $X,V$ are inverse descriptions, Lemma~\ref{circle} yields
\begin{equation}
 d\geq x_f,\qquad e\leq \tfrac8{15}r_1+\tfrac{32}{35}r_3-\tfrac12+16(d-x_f).
 \label{reduce}
\end{equation}

\section{A weighted longitude estimate for degree three}\label{app:long}
For a hemisphere one has $r_1=3/4$ and $r_3=7/64$. The combination in (\ref{reduce}) vanishes there. We will also cancel its first-order variation in the dipole loss.
\begin{lemma}\label{cubic}
Put $D=1/2-|m_f|$. For $D\leq 1/24$,
\begin{equation}
 r_3(f)\leq \tfrac7{64}+\tfrac74 D+17.72D^2,\qquad
 e\leq 5x_f^2+16(d-x_f).
 \label{near}
\end{equation}
\end{lemma}
\begin{proof}
Use height $z$ along the dipole and longitude $\phi$, with measure $\dd z/2$ times uniform longitude. Put $r=f-\sgn z$ and $Z=\int |z|^3|r|\dd\sigma$. Then $zr=-|z||r|$ and $\int |z||r|\dd\sigma=D$. Define
\begin{align*}
 T_1&=\int z^2\sqrt{1-z^2}\,r e^{i\phi}\dd\sigma,\quad
 T_2=\int z(1-z^2)r e^{2i\phi}\dd\sigma,\\
 T_3&=\int (1-z^2)^{3/2}r e^{3i\phi}\dd\sigma .
\end{align*}
The normalized degree-three associated Legendre functions give
\begin{equation}
 r_3=7(-1/8+3D/2-5Z/2)^2+
 \tfrac{525}{8}|T_1|^2+\tfrac{105}{4}|T_2|^2+\tfrac{35}{8}|T_3|^2 .
\end{equation}
Here the transverse dipole vanishes, which removes the constant in $5z^2-1$ in the order-one integral. By Cauchy--Schwarz in the measure $|z||r|\dd\sigma$,
$|T_1|^2\leq DZ-Z^2$.

To control the last two terms jointly put
\[
 A(\phi)=\int (1-z^2)^{3/2}r\,\dd z/2,\qquad
 J(\phi)=\int |z|(1-z^2)|r|\,\dd z/2 .
\]
We have $A^2/2\leq J$ pointwise. On either side of zero the measure $(1-z^2)^{3/2}|r|\dd z/2$ has density at most one, so its first absolute moment is at least half its squared mass by filling from zero. The cost in $J$ is larger, and the two masses enter $A$ with opposite signs.

Let $A_3$ be the orthogonal projection of $A$ onto the two real modes of order three. With circle averages denoted by bars, put
\[
 E_0=\overline{J-A^2/2},\qquad E_1=\tfrac12\|A-A_3\|_2^2,\qquad
 E=E_0+E_1=D-Z-|T_3|^2 .
\]
The square $A_3^2$ has no second Fourier coefficient. Therefore
\[
 |T_2|\leq E_0+\tfrac12\|A-A_3\|_2\|A+A_3\|_2
 \leq E_0+2\sqrt{DE_1}\leq2\sqrt{DE}.
\]
Indeed $\|A\|_2^2\leq2D$ and $2\sqrt{D}(\sqrt E-\sqrt{E_1})\geq E_0$ since $E\leq D$. Since $105D\leq35/8$, the last two terms of the energy are thus at most $35(D-Z)/8$. Inserting the estimate on $T_1$ cancels the linear term in $Z$ and gives the upper bound
\[
 \tfrac7{64}+\tfrac74D+\tfrac{63}{4}D^2+\tfrac{105}{8}DZ-\tfrac{175}{8}Z^2.
\]
Maximizing this quadratic in $Z$ proves the first assertion. Now $r_1=3/4-3D+3D^2$ and $x_f=2D(1-D)$. The linear terms in (\ref{reduce}) cancel and the remaining quadratic is at most $18D^2\leq5x_f^2$.
\end{proof}

\section{The squared transform}\label{app:square}
The circle identity used in Section~\ref{sec:def} controls the first harmonic through a cosine moment. The second moment gives a complementary identity for $W^2$. For odd $f$, Lemma~\ref{lem:factor} and the circle Hilbert transform isometry give
\begin{equation}\label{eq:L2frame}
 \norm{Wf}_2^2=\frac{\pi^2}{4}\E_{(x,y,n)}|A_nf(y)|^2.
\end{equation}
For hemispheres the right side equals $\pi^2/12$.

\begin{lemma}[The squared transform and the first harmonic]\label{lem:rigidity}
The integral kernel of $W^2$ with respect to $\sigma$ is
\begin{equation}\label{eq:W2}
 q(x\cdot y),\qquad q(t)=\frac{\arcsin t}{\sqrt{1-t^2}}\quad(-1<t<1).
\end{equation}
For every odd sign function $f$,
\begin{equation}\label{eq:rigidity}
 \norm{Wh_p}_2^2-\norm{Wf}_2^2
 \geq\frac13\left(\frac34-\norm{P_1f}_2^2\right).
\end{equation}
\end{lemma}
\begin{proof}
For bounded odd $f$, the semicircle average in \eqref{eq:A} is the signed full-circle average
\[
 A_nf(y)=\int_{C_x} f(u)\sgn(y\cdot u)\dd\sigma_1(u).
\]
Indeed, the two halves contribute equally by oddness.
For fixed $u,v\in C_x$ at angle $\theta$, averaging the product of the two signs over $y\in C_x$ gives $1-2\theta/\pi$.
Two independent uniform points of $C_x$ have mutual angle uniform on $[0,\pi]$.
After averaging over $x$, their law at fixed angle is the invariant pair law defining $C_f$ in Section~\ref{sec:mainproof}.
Consequently \eqref{eq:L2frame} gives
\begin{align*}
 \norm{Wf}_2^2
 &=\frac{\pi^2}{4}\int_0^\pi C_f(\cos\theta)
       \left(1-\frac{2\theta}{\pi}\right)\frac{\dd\theta}{\pi}\\
 &=\frac12\int_{-1}^1 C_f(t)\frac{\arcsin t}{\sqrt{1-t^2}}\dd t
 =\iint f(u)q(u\cdot v)f(v)\dd\sigma(u)\dd\sigma(v).
\end{align*}
The kernel is integrable against $\dd t/2$ and defines a bounded $L^2$ operator by the Schur test.
Polarization and density give \eqref{eq:W2} on odd inputs, and both operators annihilate even inputs.

For $-1<t<1$,
\[
 q'(t)=\frac1{1-t^2}+\frac{t\arcsin t}{(1-t^2)^{3/2}}\geq1.
\]
Hence $q(t)-t$ is increasing and represents $W^2-P_1/3$.
Clip this kernel to $[-M,M]$ and apply Lemma~\ref{lem:rearrangement} to $(f,f)$.
Because $f$ is an odd sign, its rearrangement is $h_p$.
Dominated convergence as $M\to\infty$ yields
\[
 \inner{f}{(W^2-P_1/3)f}\leq\inner{h_p}{(W^2-P_1/3)h_p}.
\]
Now use \eqref{eq:firstpair}.
\end{proof}

\section{The strip expansion and the two finite certificates}\label{app:cert}
The difficulty in \eqref{pairbox} is the moving singularity where two points in the equatorial strips are orthogonal. We first move the angular integral off the real axis and then expand the three denominators. This gives an absolutely convergent series with rational coefficients apart from its constant term.

\subsection{The two strips}
For the functions in \eqref{waves}, their single-frequency variant, or the small waves in \eqref{profiles} with $k=-h$, scale both $h,k$ by $\sqrt z$ and put $B(z)=\langle Wf,g\rangle$ for the corresponding real signs. Write $L=\log 2$. Subtract the common hemisphere from both responses and use $W\sgn x_3=\atanh x_3=\operatorname{arsinh} u$. The two strip integrals and the product of strips give
\begin{align*}
 B(z)&=L-J_h(z)-J_k(z)+C(z),\\
 J_h(z)&=\E_\phi\left[
 \frac{q\operatorname{arsinh}q}{\sqrt{1+q^2}}-\frac12\log(1+q^2)\right],\quad q=\sqrt z\,h(\phi),\\
 C(z)&=\Re\,\E_{\psi,r,t}\int_\Gamma
 \frac{z h_- k_+\,\dd\theta/(2\pi)}
 {(1+zh_-^2r^2)(1+zk_+^2t^2)(\cos\theta+zh_- k_+ rt)} .
\end{align*}
Here $h_-=h(\psi-\theta/2)$, $k_+=k(\psi+\theta/2)$, $\psi$ is uniform longitude and $r,t$ are independent uniform on $[0,1]$. To obtain the two factors involving $r,t$, write the slopes on the oriented strips as $\sqrt z\,h_-r$ and $\sqrt z\,k_+t$. The reciprocal scalar product contributes a factor $\sqrt{1+u^2}$ at each point, reducing the exponent in each density from $3/2$ to $1$. The mean angle is $\psi$ and the longitude difference is $\theta$. The contour is $\theta=\xi-0.4i\sin\xi$, $0\leq\xi\leq2\pi$. For complex $z$ take the analytic function with the real parts of the contour Taylor coefficients. The midpoint variable splits the imaginary displacement between the two waves.

\subsection{Justification of the contour}
On $|\Im\phi|\leq0.2$ both waves have modulus at most
\[
 0.288207\cosh(0.6)+0.0057\cosh(1.8)<0.36 .
\]
For instance, bound $e^t$, $0<t<2$, by its series through degree $29$ with remainder at most $t^{30}/(30!(1-t/31))$, and take reciprocals for $e^{-t}$. The same bound holds for $h_0,k_0$ since $0.3\cosh(0.6)<0.36$. For \eqref{profiles}, $|a|\cosh(0.6)+|c||a|^3\cosh(1.8)<0.36$ for sufficiently small $|a|$ at fixed $c$. Set $U=0.36^2$.

Replace the singular kernel by $\Re(\tau+i\varepsilon)^{-1}$, where $\tau=x\cdot y$. This converges strongly to $W$ as an operator on $L^2$. Indeed it is the average of $\ind_{\{|\tau|>\eta\}}/\tau$ with respect to the probability distribution with cumulative function $\eta^2/(\eta^2+\varepsilon^2)$ on $[0,\infty)$. The cutoffs are uniformly bounded by Lemma~\ref{lem:spectral} and uniform boundedness, and this distribution concentrates at zero.
For real $0\leq z\leq1$ the last denominator acquires the extra term
\[i\varepsilon\sqrt{1+zh_-^2r^2}\sqrt{1+zk_+^2t^2}.\] The product of principal roots has positive real part since both radicands are in the right half-plane. Fix $\psi$ and put $F(w)=h(\psi-w/2)k(\psi+w/2)$. This periodic function is real on the real axis and bounded by $U$ on $|\Im w|\leq.4$. The harmonic maximum principle applied to $\pm\Im F$ on each half strip gives
\[
 |\Im F(w)|\leq U|\Im w|/.4.
\]
This estimate avoids differentiating high frequencies. On the intermediate contour $w=\xi-i b\sin\xi$, $0\leq b\leq.4$, one has $\Im\cos w\geq b\sin^2\xi$. For $|\sin\xi|\geq.8$ this dominates the possible adverse contribution $Ub|\sin\xi|/.4$ when $b>0$, and the regularization contributes a positive imaginary part. For $|\sin\xi|<.8$, $|\Re\cos w|>.6$ dominates $U<.13$ and the small regularizer. Thus there are no poles during deformation. The ends are fixed, and one can remove the regularizer on the final contour.

On that contour $|\cos w|\geq.4$ since $|\cos w|^2=\cos^2\xi+\sinh^2(0.4\sin\xi)\geq0.16$, and the speed is at most $1.4$. For  $|z|\leq R=3$ we have $RU=0.3888<0.395$, so the three denominator moduli are at least $.605,.605,.005$. The cross integral is bounded by $400$. The identity $\operatorname{arsinh}q=q\int_0^1(1+q^2r^2)^{-1/2}\dd r$ and the logarithm series give $|B(z)|<1000$ for the analytic extension. Taking real parts of Taylor coefficients corresponds to averaging an analytic function with its reflected conjugate. With $N=40$, Cauchy's estimate gives tail at most $1000R^{-N}/(R-1)$ at $z=1$. The first $35$ terms of $2\atanh(1/3)$ approximate $\log2$ within $10^{-30}$. Together the two errors are less than $4.2\cdot10^{-17}$.

\subsection{Rational coefficients}
Write $H_a(i)$ for the Fourier coefficient of $h^a$ at frequency $i$, and $K_b(i)$ for $k^b$. They are real and even. Define $c_j^*(i)$ as the real contour mean of $\sec^j\theta\cos(i\theta)$ for matching parities. Then
\[
 c_1^*(2i+1)=(-1)^i,\quad c_2^*(2i)=(-1)^{i+1}2i,\quad
 c_{j+2}^*(i)=\frac{j^2-i^2}{j(j+1)}c_j^*(i).
\]
The first formula follows by the cosine recurrence. The integral of $\sec^2$ is zero, and integration by parts reduces the second formula to the mean of $\tan\theta\sin(2i\theta)$, which equals $(-1)^{i+1}$ for $i\geq1$ by the same recurrence. Two integrations by parts on $(\sec^j)''$ give the last formula.
Expanding the denominators, averaging over $\psi$ and grouping by the total powers on the two strips gives
\begin{equation}\label{crosscoef}
 [z^n]C=(-1)^{n-1}\!\!\sum_{\substack{a+b=2n\\a,b\geq1}}\frac1{ab}
 \sum_{i\in\mathbb Z} H_a(i)K_b(i)
 \sum_{\substack{1\leq j\leq\min(a,b)\\ j\equiv a\pmod2}}c_j^*(|i|).
\end{equation}
Only frequencies of parity $a$ contribute. The factors $1/a,1/b$ come from integration in $r,t$. Also $[z^n]J_h=(b_n+(-1)^n/(2n))H_{2n}(0)$, with $b_1=1$ and $b_n=-(2n-2)b_{n-1}/(2n-1)$ by differentiation.

To reproduce the calculation, let $D=2000000$. Start with the four nonzero Fourier coefficients of $Dh$, equal to $288207$ at $\pm3$ and $-5700$ at $\pm9$. Repeated convolution gives $D^aH_a$ through $a=80$, and $K_a=(-1)^aH_a$. Summing the above coefficients through $n=40$, with the error just proved, gives the first interval of \eqref{pairbox}. For the second, replace the expectation in \eqref{dipcalc} by $\sum_{n=0}^{40}(-1)^nH_{2n}(0)$. Its error is at most $0.294^{82}$ by the geometric remainder on the real axis. Bounding the expectation on both sides before squaring gives the claimed interval.

For \eqref{singlebox} replace the coefficients of $Dh$ by $300000$ at $\pm3$ and zero elsewhere. The identical recursion, radius and truncation order give the enclosure for $B_0$.

\end{document}